\documentclass[12pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[letterpaper,textwidth=5.65in,textheight=8.1in,centering,headheight=15pt,headsep=17pt]{geometry}
\usepackage{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Infinite games and nonprojective symmetries of four-dimensional convex bodies},pdfauthor={David Ganz},pdfsubject={Convex geometry and descriptive set theory}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}

\newcommand{\C}{\mathcal C}
\newcommand{\M}{\mathcal M}
\newcommand{\B}{\mathcal B}
\newcommand{\F}{\mathcal F}

\newcommand{\Simp}{\mathcal S}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\aff}{\operatorname{aff}}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ri}{\operatorname{ri}}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\hd}{d_{\mathrm H}}
\newcommand{\eps}{\varepsilon}
\newcommand{\sig}{\boldsymbol{\Sigma}}
\newcommand{\pig}{\boldsymbol{\Pi}}
\newcommand{\del}{\boldsymbol{\Delta}}
\newcommand{\pair}[1]{\langle #1\rangle}
\newcommand{\cat}{^{\smallfrown}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\allowdisplaybreaks[2]
\begin{document}
\title[Infinite games and face orders]{Infinite games and nonprojective symmetries of four-dimensional convex bodies}
\author{David Ganz}
\date{}
\begin{abstract}
In dimensions at most three, abstract face-order automorphisms of a convex body have only countably many orbits on finite tuples of extreme points, all Borel. In dimension four one computably compact body has an orbit complete for winning a closed game with real moves, beyond the $\sigma$-projective sets. On a Cantor set of points its orbit relation realizes every equivalence relation given by such games. Every nonempty proper face is an exposed point or segment. Two computably compact bodies of this kind have isomorphic face orders, yet no isomorphism has a $\sigma$-projective graph on points. We also characterize the compact families of prescribed simplex faces.
\end{abstract}
\maketitle
\tableofcontents
\clearpage

\section{Introduction}

Consider a compact convex set in Euclidean space. Forget the coordinates,
the distance and the topology. Keep only the inclusion order of its faces.
Which extreme points become interchangeable?

For a polytope this is a finite problem. For a strictly convex body every
permutation of the extreme points is allowed. Between these examples even
the orbit of a \emph{single} extreme point can be complicated. We determine
a dimension threshold for this phenomenon. In the low-dimensional
direction we allow arbitrary convex bodies. In the high-dimensional
direction the examples have the shortest possible list of proper facial
dimensions that includes an edge.

Our group acts on the inclusion order
\[
 \F(K)=\{F:F\text{ is a face of }K\},
\]
including $\varnothing$ and $K$. Write $u\sim_K v$ if an order
automorphism sends $\{u\}$ to $\{v\}$. The word \emph{projective} in the
title refers to the descriptive hierarchy of sets of reals. Throughout
the paper, projective classes allow real parameters. In particular the
failure of a projective description of a symmetry is stronger than a
failure of effective definability.

\subsection{The dimension threshold}

A convex body will mean a compact convex set with nonempty interior
relative to its specified affine ambient space. We use ordinary faces,
including nonexposed ones. The extreme set $\ext K$ carries the relative
topology. The group acts diagonally on its finite powers.

\begin{theorem}[Low dimensions]\label{low}
If $\dim K\le 3$, then for every positive integer $r$ the action on
$(\ext K)^r$ has at most countably many orbits. Every orbit is Borel.
Moreover the abstract face-order isomorphism problem on pairs of
three-dimensional bodies, with the Hausdorff topology, belongs to
$\del^1_2$.
\end{theorem}

The proof turns a three-dimensional face order into a graph drawn on
the two-sphere. Two-dimensional faces are important even when only
point orbits are being studied. We insert a vertex for each such face
and connect it to all its extreme points. A planar triod argument then
allows us to remove a countable set and read the remaining action from
finite and infinite paths. In particular the Borel assertion does not
require a Borel choice of representatives for all the path components.

To state the contrasting result, let
\[
 \C=2^\N,\qquad \M=\N\times\C,\qquad \B=\N^\N .
\]
Here $\N$ starts at zero. In every round of a game, player I chooses
$a_i\in\M$ and player II sees this move and chooses $b_i\in\M$.
Each move is revealed in full. For a closed set
\[
 P\subseteq X\times(\M\times\M)^\N
\]
put $W_P=\{x:\text{II can ensure }(x,(a_i,b_i)_{i\in\N})\in P\}$.
Write $\Gamma(X)$ for the class of sets obtained in this way. Strategies
are arbitrary functions unless stated otherwise. We use classical set
theory with choice. We prove the properties of $\Gamma$ that we need.

\begin{definition}\label{defcomplete}
A set in $\Gamma(X)$ is complete for $\Gamma$ if every element of
$\Gamma(\C)$ is its preimage under a continuous map from $\C$.
A relation on a Cantor space is universal for equivalence relations in
$\Gamma$ if every equivalence relation in $\Gamma(\C^2)$ is pulled back
from it by a continuous injection on points. The same injection is used
in both coordinates.
\end{definition}

\begin{theorem}[Dimension four]\label{high}
There is a computably compact body $K\subset\R^4$ all of whose nonempty
proper faces are exposed singletons or exposed segments, with the
following properties.
\begin{enumerate}
\item A computable point $u_*\in\ext K$ has an orbit complete for
$\Gamma$. In particular this orbit is outside the smallest class
containing the Borel sets and closed under complements, countable
unions and real projections.
\item On a computably embedded Cantor subset $L$ of $\ext K$, the
relation $\sim_K$ belongs to $\Gamma(L^2)$ and is universal for
equivalence relations in $\Gamma$.
\item There is a computable embedding $x\mapsto u_x$ of $\C$ into
$\ext K$ such that $u_*\sim_K u_x$ exactly when II wins the universal
closed game coded by $x$. An automorphism witnessing this comparison
can be chosen Borel on the point faces in both directions exactly
when II has a Borel winning strategy. The analogous equivalence holds
for projective graphs.
\end{enumerate}
\end{theorem}

One cannot deduce the equivalence-relation assertion from pointclass
completeness of an orbit by varying the point in the second coordinate.
An orbit by itself gives just a yes-or-no answer. To encode many
classes at once we use finite subsets of pairs of reals. Symmetric
difference gives the addition law. A point can move to another point
when a finite collection of permitted switches has exactly those two
points as its odd boundary. The infinitary part of this condition
is confined to deciding which switches may be used.

\begin{theorem}[Isomorphism and regularity]\label{pair}
There is a computably continuous family $x\mapsto K_x$ of bodies in
$\R^4$ and one computably compact body $K_*$ such that
\[
 \{x\in\C:\F(K_*)\cong\F(K_x)\}
\]
is complete for $\Gamma$. There is a computable $x_0$ in this set for
which \emph{every} such isomorphism has nonprojective graph on point
faces. The same obstruction occurs for automorphisms carrying $u_*$
to $u_{x_0}$ in Theorem~\ref{high}. All bodies have just the two kinds
of proper nonempty faces listed there.
\end{theorem}

Here a graph on point faces is the set of pairs $(v,w)$ of Euclidean
points such that the isomorphism takes $\{v\}$ to $\{w\}$. The
completeness statement for isomorphism is on the specified parameter
space. We make no upper-bound claim at this level for isomorphism of
all four-dimensional convex bodies.

\subsection{The geometric problem}

For a compact metric space $X$ let $[X]^{\le k}_+$ be the space of nonempty
subsets of cardinality at most $k$, with the Hausdorff metric. A family
$\Simp$ is hereditary if it contains all nonempty subsets of each
member. We always require all singletons.

\begin{theorem}[Exact realization]\label{geom}
Let $X$ be a nonempty compact subset of the line and $k\ge2$. For a
hereditary family $\Simp\subseteq [X]^{\le k}_+$ containing the singletons,
the following are equivalent.
\begin{enumerate}
\item $\Simp$ is closed.
\item A convex body in $\R^{2k}$ has a topologically embedded copy of
$X$ among its extreme points, with the nonempty proper faces precisely
the simplices on the sets in $\Simp$ and the remaining singleton extreme
points. Every nonempty proper face is exposed.
\item Such a realization exists in some finite dimension if the
requirement of exposure is dropped.
\end{enumerate}
The dimension $2k$ is sharp even for finite $X$. Compact data admit a
uniform effective construction. Finite data admit a rational
spectrahedral realization of order linear in $|\Simp|$ for fixed $k$.
\end{theorem}

The case $k=2$ is the one used for games. One must preserve the
\emph{absence} of each unwanted edge. Merely producing a body
containing the given segments as exposed edges would be insufficient.
The proof uses the polynomial which exposes a set of at most $k$ points
on a moment curve. We modify its affine inequality off the curve by a
convex function. Every segment meeting the boundary in its interior
then lies in a single prescribed simplex. This also controls
nonexposed faces.

\subsection{Context and plan}

Faces of closed convex sets and their relative interiors are treated
in Rockafellar~\cite{Rock} and Schneider~\cite{Schneider}. The order
distinction between faces and exposed faces matters for questions
involving polarity and normal cones, as in Weis~\cite{Weis}.
For finite configurations the moment-curve argument belongs to the
classical theory of neighborly polytopes
\cite{Gale,Ziegler}. Our use of convex bodies allows omission of all
unprescribed positive-dimensional proper faces. Specifying which
\emph{dimensions} occur is a different problem. See Roshchina and
Tun\c{c}el~\cite{RT} for spectrahedral realizations with prescribed
facial dimensions. The finite construction below prescribes incidence
on a marked set, allows unmarked singleton faces and needs no
projection of its matrix inequality.

Moore's theorem on disjoint plane triods~\cite{Moore} supplies the
topological reason for the lower dimension bound. The Borel
classification argument uses standard countable-section results and
the perfect set theorem for analytic sets, for which we give references
to Kechris~\cite{Kechris}. The comparison of equivalence relations
by reductions is as in Friedman and Stanley~\cite{FS} and
Gao~\cite{Gao}. There is a significant difference between the order
of a polytope or a countable structure and the orders studied here.
The latter can have continuum many elements in a single connected
incidence pattern.

There is a precedent for encoding logical quantification by
multiplicities of subtrees. Kuske, Liu and Lohrey
\cite{KLL1,KLL2} study isomorphism of automatic structures and the
complexity of isomorphism for $\omega$-automatic trees of finite
height. Our trees have unbounded depth and use a matching rule which
can be continued indefinitely. We work with topological presentations,
without requesting an automaton. The proof passes a strategy to a
bijection and back. This extra information is needed for
Theorem~\ref{pair}.

Games with a closed winning condition are classical
\cite{GS,Mosch}. For the class of $\sigma$-projective sets and its
relationship with games see Aguilera, M\"uller and Schlicht~\cite{AMS}.
Our use of that class is a separation by a universal set. We use no
determinacy assumption for projective or $\sigma$-projective games.
In particular our lower bound concerns the complexity of the set of
parameters admitting strategies, even when the verification of a
loss takes only a finite observation.

We first prove the geometric realization theorem, including stability
under changes of its compact input. We then prove the low-dimensional
classification. The rest of the paper constructs the games, translates
strategies into tree symmetries, treats their regularity and finally
assembles the equivalence-relation and isomorphism results. The two
geometric parts are independent of the game analysis. We also show that the Borel comparison on the same body is $\sig^1_2$-complete and that the examples occur in every Hausdorff neighborhood of a four-dimensional convex body.

\section{Prescribing the positive-dimensional faces}\label{realization}

We work first in an arbitrary Euclidean space with norm $\|\cdot\|$.
A convex subset $F$ of $K$ is a face if a relatively interior point
of a nondegenerate segment in $K$ can belong to $F$ only when both
endpoints do. A point face is a singleton whose point is extreme.
An exposed proper face is the full locus of maximizers of a nonconstant
affine functional on $K$.

\subsection{Relative interiors and limiting faces}

We recall some finite-dimensional facts to make clear the role of
ordinary faces. The relative interior of a nonempty convex subset
is nonempty, since the subset contains a simplex spanning its affine
hull. If $x\in\ri F$ and $y\in F$ is distinct from $x$, the segment
from $y$ to $x$ extends beyond $x$ in $F$. Thus any face containing
$x$ contains $F$. The same extension works for $y\in K\cap\aff F$
if $F$ is a face. In particular
\begin{equation}\label{affface}
 F=K\cap\aff F .
\end{equation}
Faces of a compact convex set in our setting are compact. A proper
face misses the interior, so a support at a relative interior point
yields a proper exposed face containing it. The face property passes
from a face of a face to the entire body by applying the defining
condition twice.

We use also that a compact convex set is the convex hull of its extreme
points. In finite dimension this follows by induction. Express an
interior point on a chord between two boundary points, and put each
boundary point in an exposed proper face by separation. Apply the
induction hypothesis there, using transitivity of faces. Dimension
zero starts the induction. This proof applies to relative interiors
inside affine hulls. It shows that a segment face has exactly two
extreme points and any face of dimension at least two has at least
three.

\begin{lemma}\label{closedfamily}
Any realization as in Theorem~\ref{geom}(3) forces $\Simp$ to be
closed.
\end{lemma}

\begin{proof}
Suppose $S_j\to S$ in the Hausdorff metric with $S_j\in\Simp$.
Write $v$ for the embedding. Choose a unit normal $u_j$ supporting
the body on the simplex spanned by $v(S_j)$, possibly with a larger
contact set. Pass to a convergent subsequence with limit $u$. The
support function is continuous on the unit sphere by boundedness.
For every $s\in S$ choose $s_j\in S_j$ approaching $s$. Passing to
the limit in the support equality gives
\[
  u\cdot v(s)=\max_{y\in K} u\cdot y .
\]
The maximizing face is proper because the body is full-dimensional
and $\|u\|=1$. If $S$ has two or more points, this face must be a
listed simplex. Each $v(s)$ is extreme, so each occurs among its
vertices. Heredity gives $S\in\Simp$. Singletons were required
independently.
\end{proof}

The limiting argument cannot simply assume that limits of faces are
faces. A larger face could occur at the limit. The simplex and
heredity hypotheses are what allow us to descend to a subface.

\begin{lemma}\label{radon}
The full family of nonempty subsets of size at most $k$ on $2k+1$
points has no realization in dimension at most $2k-1$.
\end{lemma}

\begin{proof}
Use the affine dependence argument of Radon~\cite{Radon}. Among
$2k+1$ images in such a dimension there is an affine dependence with
positive and negative coefficients. Normalizing their two sums gives
convex combinations with a common value on disjoint nonempty sets.
The smaller set has size at most $k$. Its hull is a face, so every
point of the second combination with positive weight must belong
to that hull, by repeated application of the segment property.
This contradicts extremality and distinctness.
\end{proof}

\subsection{Strictness away from a convex set}

Let $D$ be the closed ball of radius $R>0$ about the origin. Put
\[
 \tau(x)=1+R^2-\|x\|^2 .
\]
In the open ball where $\tau>0$, for a nonempty closed convex set
$A$ and $q>1$ define
\begin{equation}\label{penalty}
 \Phi_{A,q}(x)=\frac{\dist(x,A)^q}{\tau(x)^{q-1}}.
\end{equation}
The set $A$ need not be contained in $D$.

\begin{lemma}\label{strict}
The function $\Phi_{A,q}$ is convex and continuous. For distinct
$x,y$ and $0<t<1$ its convexity inequality is strict as soon as at
least one endpoint is outside $A$. On $D$ we have
$0\le\Phi_{A,q}\le\dist(\cdot,A)^q$.
\end{lemma}

\begin{proof}
For $r\ge0$ and $u>0$ write $f(r,u)=u(r/u)^q$. The perspective
operation in convex analysis~\cite{BV} here follows by applying
Jensen's inequality to the quotients $r_i/u_i$ with weights
proportional to $t_i u_i$, where $t_i$ are the original weights.
Thus $f$ is convex. It increases in the first variable and decreases
in the second, strictly in the second when $r>0$.

Distance to a convex set is convex by combining near-minimizers.
Write $z=(1-t)x+ty$ and let $\bar r,\bar u$ be the corresponding
averages of the two distances and of the two values of $\tau$.
Then
\[
 \dist(z,A)\le\bar r,\qquad
 \tau(z)=\bar u+t(1-t)\|x-y\|^2 .
\]
When $\bar r>0$ and $x\ne y$ we get
\[
 f(\dist(z,A),\tau(z))\le f(\bar r,\tau(z))
 < f(\bar r,\bar u)\le(1-t)\Phi_{A,q}(x)+t\Phi_{A,q}(y).
\]
If $\bar r=0$ the segment is in $A$. Continuity is immediate and
the upper estimate follows from $\tau\ge1$ on $D$.
\end{proof}

Ordinary distance raised to a power can be constant on a segment
parallel to a flat part of $A$. The strictly concave denominator
variable removes precisely this difficulty while leaving $A$ in the
zero set. We record the implication for an intersection, since
compactness of the constraints will matter later.

\begin{proposition}\label{active}
Suppose $K$ is a full-dimensional intersection of $D$ with
\[
 g_a(x)=p_a(x)+\lambda_a\Phi_{A_a,q}(x)\le0
 \qquad(a\in I),
\]
where $I$ is compact, $p_a$ affine, $\lambda_a>0$, the functions
are jointly continuous near $D$, and there is a common strictly
feasible point in the interior of $D$. Suppose also that
$K\cap A_a$ is a nonempty simplex on which $p_a=0$. Then each of
these simplices is an exposed face provided $p_a$ is nonconstant.
Every nonsingleton proper face of $K$ is a face of one of these
simplices. Each extreme point outside their union is exposed.
\end{proposition}

\begin{proof}
The inequality implies $p_a\le0$, and equality requires membership
in $A_a$. This proves the first assertion. At a boundary point
strictly inside $D$ there must be an active $a$. Otherwise the
maximum of the constraints would be negative, and remain negative
in a neighborhood by compactness and continuity.

Take $x\in\ri F$ for a nonsingleton proper face. Strict convexity of
the ball excludes its boundary. Fix an active $a$. For every
$y\in F$ distinct from $x$ take $z\in F$ with $x$ strictly between
$y$ and $z$. The equality $g_a(x)=0$ precludes strict convexity
between $y,z$, since both endpoint values are nonpositive. Hence
$y,z\in A_a$ by Lemma~\ref{strict}. This proves
$F\subset K\cap A_a$, and the face property restricts to that
simplex.

Now take an extreme point $x$ outside the union. A point on the
sphere is exposed by its radial functional. Otherwise choose an
active $a$ and consider just its sublevel set intersected with $D$.
The point $x$ is on this set's boundary. Indeed, if it were interior,
the segment from a strictly feasible point to $x$ could be extended
inside the sublevel set, contradicting convexity at $x$. Take a
supporting hyperplane there. A second contact in $K$ would give a
strictly feasible midpoint for this constraint by Lemma~\ref{strict}.
The midpoint is strictly inside the ball and therefore interior to
the single-constraint body. This contradicts support.
\end{proof}

\subsection{Moment-curve inequalities}

Normalize $X$ into $[0,1/4]$ by a positive affine map. Set
\[
 d=2k,\qquad v(t)=(t,t^2,\ldots,t^d),\qquad R=1 .
\]
The image of $[0,1/4]$ lies strictly inside $D$, since
$\sum_{j\ge1}4^{-2j}=1/15$. Choose an integer $L$ bounding the
Lipschitz constant of $v$ on $[0,1]$, for instance $L=d^2$. Take
\[
 I=\{a\in[0,1/4]^k:\{a_1,\ldots,a_k\}\in\Simp\}.
\]
The support map to the finite-set space is $1$-Lipschitz in the
maximum metric. Thus $I$ is compact. For $a\in I$ define
\[
 A_a=\conv\{v(a_1),\ldots,v(a_k)\},\qquad
 p_a(v(t))=-\prod_{i=1}^k(t-a_i)^2 .
\]
The latter formula specifies a unique affine functional on $\R^d$
by the coefficients, with last coefficient $-1$. Repetitions are
allowed. By the Vandermonde determinant any $d+1$ distinct curve
points are affinely independent, and so are any smaller number.

Fix $\lambda=(2L^d)^{-1}$ and take
\begin{equation}\label{body}
 K(\Simp)=D\cap\bigcap_{a\in I}
 \{x:p_a(x)+\lambda\Phi_{A_a,d}(x)\le0\}.
\end{equation}
For $v(t)\in D$ and $t\in[0,1]$, put $m=\min_i |t-a_i|$. Then
\[
 -p_a(v(t))\ge m^d,\qquad
 \lambda\Phi_{A_a,d}(v(t))\le \tfrac12m^d .
\]
Thus every such point satisfies the constraint, strictly unless
$t$ belongs to its support. Taking $t=1/3$ gives a common strict point
since $\sum_{j\ge1}3^{-2j}=1/8$. Every prescribed simplex lies in
$K(\Simp)$ by convexity. Distance to the simplex is jointly
continuous since matching the vertices and using the same coefficients
in a convex combination gives a Hausdorff estimate. All hypotheses of
Proposition~\ref{active} hold. The subfaces found there are prescribed
as well, by heredity. The remaining singletons inside a simplex are
its vertices when extreme and have their own exposing inequalities.
This proves the geometric equivalence in Theorem~\ref{geom}.

\begin{corollary}\label{extras}
There are exactly continuum many extreme points of $K(\Simp)$ outside
$v(X)$. None belongs to a nonsingleton proper face.
\end{corollary}
\begin{proof}
As $t$ increases from $1/3$ to $1$, the curve meets the unit sphere.
At that point all inequalities other than the ball are strictly
satisfied with uniform slack. A relatively open patch of sphere
survives in the body and can be chosen disjoint from $v(X)$. Each
of its points is exposed by the ball. The upper cardinal bound holds
in Euclidean space. The final assertion follows from the simplex
description.
\end{proof}

\section{Stability, effectiveness and finite pencils}\label{stability}

We specify the uniformity of the realization. For nonempty compact
subsets $A,B$ of a metric space write
\[
 \hd(A,B)=\max\{\max_{a\in A}\dist(a,B),
                     \max_{b\in B}\dist(b,A)\}.
\]
This convention is used twice when comparing two families of finite
sets. For products of Cantor spaces we use the maximum of the usual
prefix metrics. A compact name gives finite rational approximations
in Hausdorff distance to any prescribed accuracy $2^{-j}$. In a
Cantor space we may use eventually zero points, or equivalently
record the finite list of basic cylinders of a given depth which
meet the set. In a finite-set space the approximating elements are
themselves finite sets. These conventions agree with the standard
representations of computable compact metric sets
\cite{Weihrauch,Brattka}. We supply the direct algorithms needed here.

\subsection{A Lipschitz estimate}

\begin{proposition}\label{lipschitz}
On the closed hereditary families in $[0,1/4]$ above, allowing the
compact vertex set to vary, $\Simp\mapsto K(\Simp)$ is Lipschitz in
Hausdorff distance, with a computable constant depending only on $k$.
\end{proposition}

\begin{proof}
For a set $S$ write $S^k$ for its Cartesian power. Heredity gives
\[
 I(\Simp)=\bigcup_{S\in\Simp} S^k.
\]
A tuple in $S^k$ can be matched coordinatewise to one in $(S')^k$
with error at most $\hd(S,S')$. Repeated coordinates do not affect
this comparison. It follows that the tuple sets are at Hausdorff
distance at most $\hd(\Simp,\Simp')$.

For tuples at distance $\delta$, the corresponding simplices are at
distance at most $L\delta$. The product defining $p_a$ has $d$
linear factors with coefficient sum in absolute value at most $2$
per factor. Telescoping, the sum of absolute coefficient differences
is at most $d2^{d-1}\delta$. Since each coordinate on $D$ has
absolute value at most one, this bounds the change of $p_a$ there.
For $x\in D$, both distances to the simplices are at most two and
differ by at most $L\delta$. Therefore the change in $g_a$ is at most
$C_d\delta$ for
\[
 C_d=d2^{d-1}(1+\lambda L).
\]
The maxima of these functions over the two tuple sets consequently
differ on $D$ by at most $e=C_d\hd(\Simp,\Simp')$.

The point $w=v(1/3)$ has slack at least
$\rho=\tfrac12(1/12)^d$ in every tuple inequality of both systems.
For $x\in K(\Simp)$ the point
\[
 x'=\frac{\rho}{\rho+e}x+\frac{e}{\rho+e}w
\]
belongs to $K(\Simp')$ by convexity. The ball constraint is preserved
and $\|x-x'\|\le2e/\rho$. Reversing the roles gives the claim.
\end{proof}

A uniform interior margin is essential in this estimate. Controlling
the error in the values of defining functions alone does not in
general control their zero sublevel sets. The extra portion of the
moment curve outside the available parameter interval supplies the
margin and, independently, the isolated point faces in
Corollary~\ref{extras}.

\begin{proposition}\label{computable}
A compact name of $\Simp$ uniformly yields one for $K(\Simp)$.
The conclusion holds relative to an input oracle. In particular a
computably continuous family of the former gives a computably
continuous family of the latter.
\end{proposition}

\begin{proof}
For the original unnormalized data take a rational bound on $X$ from
a coarse approximation and choose a rational affine normalization.
On normalized data form the tuple approximations by taking powers
of the finite approximate sets and their union, as in the previous
proof. Endpoints of approximate sets can be clipped to the fixed
interval. For a finite tuple the distance to $A_a$ is the minimum of
\[
 \left\|x-\sum_i c_i v(a_i)\right\|,
 \qquad c_i\ge0,\quad \sum_i c_i=1.
\]
Rational nets in this coefficient simplex suffice since the vertices
have norm at most one. Thus the maximum constraint on the unit ball
is computable by the previous estimates. This computation extends to
a fixed larger closed ball, say of radius $11/10$, with adjusted
bounds since $\tau$ stays positively bounded away from zero.

For detail on recovering the compact set, enumerate open rational
balls certified to be outside $D$ or to lie in the larger ball with
strictly positive maximum constraint throughout. The latter test
uses a computable Lipschitz bound on the larger ball. Such a bound
follows from the bounded affine coefficients, the $1$-Lipschitz
distance and the bounded derivatives of $r^d/u^{d-1}$ on the
relevant compact rectangle with $u>0$. These balls cover the open
complement. Simultaneously enumerate rational points strictly
feasible for the ball and maximum constraints. They are dense in
the body by mixing with $w$ and approximating the strict points.

Given $\eps>0$, test whether the complement balls enumerated so far
and open $\eps$-balls about the enumerated strict points cover a
fixed rational box containing $D$. This covering test is
semidecidable by subdivision into small cubes, requiring each closed
cube to be inside one of the balls. Compactness and the Lebesgue
number property ensure success for some finite stage and mesh.
Dovetail these tests. At success the selected strict points are
inside the body and their $\eps$-balls cover it. The computation uses
only finitely much input precision for each requested tolerance.
\end{proof}

\subsection{A finite-dimensional extension}

The one-dimensional parameter is used to keep the number of
monomials small. A corresponding characterization of abstract
compact vertex spaces follows.

\begin{proposition}\label{finiteembedding}
Let $X$ be a nonempty compact metrizable space and $\Simp$ hereditary
as above. Realization in some finite dimension is equivalent to
closedness of $\Simp$ and embeddability of $X$ into finite-dimensional
Euclidean space. In the affirmative case one can require exposure of
every nonempty proper face. An embedding into $\R^p$ with $p\ge1$
gives sufficient ambient dimension
\[
 \binom{p+2k}{2k}-1 .
\]
\end{proposition}
\begin{proof}
Necessity uses Lemma~\ref{closedfamily} and the required embedding.
A homeomorphism between compact metric spaces and its inverse are
uniformly continuous, so the finite-set topology is unchanged.
Normalize a given embedding into $[0,1/4]^p$. Use the vector of all
nonconstant monomials through degree $2k$ on $[0,1]^p$. The
polynomial
\[
 -\prod_{i=1}^k\|t-a_i\|^2
\]
is the restriction of a nonconstant affine functional of that vector.
Any at most $k$ distinct parameters yield affinely independent
vectors. Indeed choose a linear functional taking distinct values
on the parameters, avoiding finitely many hyperplanes. Univariate
interpolation at these values gives the affine tests separating the
vectors. The monomial map has a finite Lipschitz bound on the cube.
Use a ball containing the entire cube image in its interior and take
a common strict point at the image of $(1,\ldots,1)$. The proof of
\eqref{body} with exponent $2k$ applies using Euclidean parameter
distance. Proposition~\ref{active} then gives all the claims.
\end{proof}

\subsection{Rational spectrahedra for finite families}

We now prove the remaining finite assertion of Theorem~\ref{geom}.
Here we may relabel the vertices by distinct rational parameters.
A spectrahedron means the set where a symmetric affine matrix pencil
is positive semidefinite, with no auxiliary variables. General results
on the facial structure of such sets include Ramana and
Goldman~\cite{RG}. The construction will identify every face directly.

For each nonempty member $S$ choose one $k$-tuple $a$ with support
$S$, using repetitions if necessary. Keep $p_a,A_a$ and write
\[
 E_a=\aff A_a,\qquad Q_a(x)=x-\operatorname{proj}_{E_a}x.
\]
The map $Q_a$ is rational affine. For a vertex $v_0$ and a matrix $B$
of independent differences spanning the direction of $E_a$, the
projection is
\[
 v_0+B(B^\top B)^{-1}B^\top(x-v_0).
\]
For a singleton it is simply the constant $v_0$.

Inside the unit ball impose for each selected tuple
\begin{equation}\label{affpenalty}
 p_a(x)+\lambda\|Q_a(x)\|^2/(2-\|x\|^2)\le0 .
\end{equation}
Choose $\lambda>0$ rational and small enough to ensure strict
inequality at the extra point $v(1/3)$ and at each vertex outside
the support of the corresponding tuple. This is a finite test of
strict inequalities at $\lambda=0$. On the support the left side
is zero. Thus the body $K'$ contains every prescribed simplex and
has a common strict point.

\begin{lemma}\label{bary}
For every selected $a$ we have $K'\cap E_a=A_a$.
\end{lemma}
\begin{proof}
If the support is a singleton this is immediate. For any vertex $i$
of a larger support take the selected tuple $a'$ for the face
obtained by deleting it. The restriction of $p_{a'}$ to $E_a$
vanishes at all other vertices and is strictly negative at $i$.
It is therefore a negative constant times the $i$th barycentric
coordinate. The inequality $p_{a'}\le0$ proves nonnegativity of
that coordinate. Applying this to every deletion proves the reverse
inclusion.
\end{proof}

Since the affine functional $p_a$ vanishes on $E_a$, we can use
Proposition~\ref{active} with closed convex sets $E_a$ and exponent
two. Lemma~\ref{bary} supplies its simplex hypothesis. In particular
extending the penalty's zero set to an entire affine span has created
no new boundary segments outside the required simplices.

The ball has the pencil with diagonal blocks $1,I_d$ and off-diagonal
column $x$. For \eqref{affpenalty} use
\[
 \begin{pmatrix}
 -p_a(x)/\lambda& Q_a(x)^\top &0\\
 Q_a(x)&2I_d&I_d\otimes x^\top\\
 0&I_d\otimes x&I_{d^2}
 \end{pmatrix}\succeq0 .
\]
The last Schur complement leaves middle block $(2-\|x\|^2)I_d$,
positive definite throughout the ball. Taking its Schur complement
gives \eqref{affpenalty}. The direct sum is strictly feasible and has
order
\[
 1+d+(1+d+d^2)|\Simp| .
\]
Together with Lemma~\ref{radon} this proves Theorem~\ref{geom}.
No bound on the coefficient heights is needed.

\begin{example}\label{finiteexample}
For $k=2$ take a graph on five marked vertices and prescribe all
ten edges. The resulting rational spectrahedron in four variables
has those ten segments as its only positive-dimensional proper faces.
Every pair of marked vertices is joined, yet there is no triangular
face. Dropping an edge requires omitting its tuple before choosing
the affine penalties. Any remaining prescribed segment still has
its two endpoint inequalities. For a sequence of finite graphs
approaching an infinite compact family the uniform construction
\eqref{body} is preferable, since the choice of $\lambda$ for
\eqref{affpenalty} can depend on the smallest separation in the list.
\end{example}

\section{Planarity of the incidence graph in dimension three}\label{plane}

For the lower bound we leave the special realizations and use a
general three-dimensional convex body $K$. The first step is to
replace its face order by a graph on a space of two types of vertices.
A line segment is encoded by adjacency of its endpoints. A facet
instead receives its own vertex. Here a facet means a two-dimensional
proper face, regardless of the number of its extreme points.

\subsection{Which graph records the order?}

Let $G_K$ have point vertices $\ext K$ and plane vertices the facets
of $K$, distinguished by two colors. Put in the following edges.
\begin{enumerate}
\item Join two distinct point vertices if their segment is a face.
\item Join a point vertex to a plane vertex if the point lies on
that facet.
\end{enumerate}
There are no edges between plane vertices. We allow arbitrary
cardinalities of neighbor sets.

\begin{lemma}\label{recover}
Isomorphisms of face orders of three-dimensional bodies correspond
bijectively to color-preserving graph isomorphisms of the associated
graphs. Under this correspondence the actions on extreme points
agree.
\end{lemma}
\begin{proof}
An atom in the order, that is, a minimal nonempty element, is exactly
a point face. A nonempty proper face with precisely two atoms below
it is a segment by the convex-hull property. One with at least three
is a facet. Thus adjacency of each specified kind is recovered by
order tests. Conversely a graph isomorphism acts on vertices and on
pairs of point vertices joined by an edge. This recovers all elements
except the greatest and least, whose images are prescribed. A segment
belongs to a facet exactly when both endpoints do. Distinct facets
cannot properly contain each other by \eqref{affface}. This verifies
all comparisons and determines the order map uniquely.
\end{proof}

Replacing the first rule by the existence of a common proper upper
bound would create all diagonals of a planar polygonal facet. Such a
graph need not be planar. Encoding each facet separately avoids that
problem while retaining even nonexposed segment faces.

\begin{lemma}\label{draw}
The graph $G_K$ admits a drawing on the two-sphere by simple arcs
whose interiors are disjoint and contain no vertices.
\end{lemma}
\begin{proof}
Each facet is exposed. A supporting plane at a relative interior
point contains the facet and its intersection with $K$ is the facet
by \eqref{affface}. Choose a relative interior point of each facet
to serve as its vertex. Draw all the point-to-point edges by their
actual segments, and join each chosen facet point to its incident
point vertices by straight segments in that facet.

Distinct face segments cannot meet in the interior of either by
the face property. The interior of a spoke from a facet vertex
lies in the relative interior of the facet. Relative interiors of
different faces are disjoint, by the extension argument of
Section~\ref{realization}. Within one facet different spokes have
disjoint interiors since at most one extreme point lies on a given
ray from the chosen center. The drawing therefore has the claimed
incidences on the boundary of $K$. Radial projection from an interior
point maps that boundary continuously and bijectively onto the
sphere, since each ray has exactly one boundary point. This is a
homeomorphism by compactness.
\end{proof}

This use of drawing imposes no local finiteness assumption. Other edges
can accumulate arbitrarily near a given vertex or arc. The argument
below only compares finitely many arcs at a time.

\subsection{The planar obstruction}

Call a vertex a branch vertex if it has at least three distinct
neighbors. In particular every plane vertex is a branch vertex.
Recall that a simple triod is the union of three nondegenerate
simple arcs meeting only at one common endpoint. We give the short
planar argument relevant here, a case of Moore's triod theorem
\cite{Moore}.

\begin{lemma}\label{triod}
A graph with a drawing as in Lemma~\ref{draw} has at most countably
many branch vertices.
\end{lemma}

\begin{proof}
At each branch vertex choose three incident arcs and retain their
initial thirds measured in some fixed parametrization of each
undirected arc. When both ends choose the same arc these initial
thirds do not meet. We have a pairwise disjoint family of simple
triods on the sphere.

For each triod choose three disjoint closed spherical disks about
its three tips, missing the center. Require each disk to miss the
other two arms, with the designated tip in its interior. This can
be done with disk centers from a countable dense set and rational
small radii since each tip has positive distance from the union of
the other two compact arms. If uncountably many triods existed, three
distinct ones would have the same triple of disks.

Truncate each of those nine arms at its first hit of the designated
closed disk. Within each disk join the three hits to a new central
point by arcs meeting only at that point. These arcs can be radial in
disk coordinates, since the hits are distinct boundary points.
The three original triod centers and three new central points now
give a drawing of $K_{3,3}$ without crossings. This contradicts
the planar bipartite bound $e\le 2v-4$ for this graph, from Euler's
formula and the fact that its faces would have boundary length at
least four. See also the planar graph treatment in
Diestel~\cite{Diestel}.
\end{proof}

\begin{corollary}\label{branch}
For each $K$ as above, the set $D_K$ of branch vertices is countable.
Outside $D_K$ all vertices are points and the induced graph has
degree at most two.
\end{corollary}

Two features of this proof will be used. First, no edge has to be
an exposed face. Second, facets with infinitely many extreme points
still count as single vertices, so their occurrence does not change
countability of $D_K$.

\subsection{Borel incidence, including the varying body}

We spell out the uniform presentation, to avoid selecting support
planes by a nonmeasurable rule. Work on the hyperspace of nonempty
compact subsets of $\R^3$ with Hausdorff distance. It is Polish, as
follows also by completing finite rational subsets in that distance.
Convexity is closed by passage to limits of segments. Full dimension
is relatively open among convex compact sets by persistence of a
tetrahedron of positive volume. Thus the set of bodies carries a
standard Borel structure. A standard Borel space here means a
measurable space Borel isomorphic to a Borel subset of a Polish space.

\begin{lemma}\label{boreldrawing}
There are Borel vertex and edge predicates for the family $G_K$
with $K$ varying. The branch vertices admit a sequence of partial
Borel enumerating functions with no repetitions in any fiber.
\end{lemma}
\begin{proof}
Use disjoint copies of $\R^3$ and the unit sphere as the ambient
spaces of the two vertex colors. Membership of a point in $K$ is
closed. A point is nonextreme in $K$ if and only if it is the midpoint
of two members of $K$ at distance at least $1/n$ for some positive
integer $n$. At a fixed threshold this is a closed condition on pairs
$(K,x)$. Convergent compact sets are uniformly bounded, so one can
pass to convergent subsequences of the two witnesses. Thus the
extreme-point predicate is Borel and in each fiber $\ext K$ is
$G_\delta$.

Represent a facet by its outward unit normal. The support value
\[
 h(K,u)=\max_{x\in K}u\cdot x
\]
is continuous in $(K,u)$. Existence of three points at this support
with triangle area at least $1/n$ is closed by the same boundedness
argument. Taking the union over $n$ gives exactly the normals to
facets. The map from facets to normals is bijective, since in full
dimension a supporting plane through three noncollinear points
has unique outward unit normal. The incidence test $u\cdot x=h(K,u)$
is now available without any choice of a facet center.

For distinct extreme $x,y$ put $m=(x+y)/2$. The segment fails to be
a face if and only if there is a chord of $K$ with midpoint $m$
in a direction independent of $y-x$. One direction follows at once
from the face condition. Conversely suppose the face condition fails
at $z\in[x,y]$. The endpoints are extreme, so $z$ is strictly
between them. The chord through $z$ witnessing failure cannot lie
in the same line since $K$ intersects that line in exactly $[x,y]$.
Take a small symmetric portion of the chord about $z$ and mix both
ends with the same point of $[x,y]$, with the same weight, so that
their midpoint becomes $m$. Such a mixture exists with positive
weight on the chord because $m$ belongs to the relative interior
of $[x,y]$. The transverse direction is preserved. The existence
of the resulting chord is a countable union of closed tests by
requiring the norm of the cross product of its direction vector
(end difference) with $y-x$ to be at least $1/n$. This proves
Borelness of point adjacency.

The branch test is Borel as well, but the reason requires care
because the original degree can be uncountable. Existence of three
distinct neighbors is at first an analytic test. We give a direct
Borel test using the drawing. A facet always passes. For an extreme
point, existence of at least $j$ incident facets is Borel by
countable sections, since the facet normals form a countable set
by Corollary~\ref{branch}. For its segment neighbors we use the
following alternative test.

Fix $K,x$ with $x\in\ext K$. Let $D$ be the boundary minus
the relative interiors of its facets. This is compact. Indeed
the relative interior of a facet is relatively open in the boundary.
To see this, place a small planar disk around the given point in
the facet and join it to any interior point. Cross-sections of the
resulting cone just below the supporting plane contain disks of
radii bounded away from zero with centers approaching the given
point. This fills an inner half-neighborhood with interior points
off the supporting plane.

A point $z\in\partial K$ lies in a facet relative interior precisely
when there are two independent directions of chords centered there.
If they exist, a support at $z$ contains both chords and their
two-dimensional convex hull around $z$. Conversely a relative
interior disk supplies such chords. The condition is Borel uniformly
by the two-chord version of the preceding cross product test.
Boundary membership is Borel by the existence of a unit support
normal, a compact witness. Thus $D$ varies Borelly as a membership
predicate, with closed sections in the point variable.

We can now count distinct segment neighbors without demanding
extremality of the witnesses. Take $y\in K$ distinct from $x$ with
$(x+y)/2\in D$. A support at this midpoint contains $x,y$. If its
contact face has dimension one, it is a segment through them. If
it is a facet, the midpoint is on its relative boundary. A relative
support there inside the facet produces a segment face containing
$x,y$ by transitivity. In either case $x$ is an endpoint by
extremality, and the direction from $x$ specifies the segment
uniquely. Conversely every such edge supplies a witness. There
are at least $j$ such edges just when one can choose $j$ witnesses
with pairwise noncollinear directions, as opposite rays cannot
occur at an extreme point. For fixed $K,x$ these witnesses form a
$\sigma$-compact set, putting positive lower thresholds on lengths
and cross product norms. Hence the test is Borel by the
Arsenin--Kunugui projection theorem \cite[Theorem 18.18]{Kechris}.
Combining the two neighbor counts gives the branch test.
Finally apply the Lusin--Novikov theorem
\cite[Theorem 18.10]{Kechris} to its countable sections and delete
repetitions, using least indices.
\end{proof}

In this argument the two countable-section statements concern
projections of Borel relations with countable fibers, and the
$\sigma$-compact projection is applied with finite tuples of
Euclidean points as the witness space. Merely knowing that each
fiber of an analytic branch test is countable would not justify
the enumeration. For instance an analytic non-Borel set times a
singleton would have that property.

\section{Path types and the low-dimensional upper bound}\label{paths}

We now distinguish the problem of describing the orbits of a fixed
body from that of classifying a family. For a fixed body a countable
partition into Borel pieces, each contained in one orbit, suffices.
For varying bodies the multiplicities of the pieces also matter.

\subsection{Removing the branch vertices}

Enumerate the elements of $D_K$ by the partial functions of
Lemma~\ref{boreldrawing}, using a subset of $\N$ as indices.
Write $P_K$ for the induced graph on vertices outside $D_K$.
Each of these is a point vertex. At $v\in P_K$ keep a label
\[
 \lambda(v)=\{i:v\text{ is adjacent in }G_K
                       \text{ to branch vertex }i\}.
\]
It is a subset of $\N$ of size at most $2-\deg_{P_K}(v)$. The
map to finite subsets of $\N$ is Borel since each individual
test is Borel. All components below mean connectivity by
\emph{finite} paths, with no limit points adjoined.

\begin{lemma}\label{types}
There is a countable list of possible isomorphism types of labeled
components of $P_K$, using the actual branch indices as labels.
For each type, the vertices lying in components of that type form
a Borel set uniformly in $K$. The assertion also holds with finitely
many ordered marked vertices on one component.
\end{lemma}

\begin{proof}
A connected simple graph of maximum degree two is a finite path
(possibly a single point), a finite cycle, a one-way infinite path,
or a two-way infinite path. To verify this, start a walk from a
vertex, continuing along the unused direction when possible and
stopping on repetition. A repetition yields a cycle which exhausts
its component. Otherwise follow the opposite direction too. There
can be no vertex off the resulting path connected to it, since the
first additional edge would allow an extension or give degree at
least three.

Only a vertex of degree zero or one in $P_K$ can have a nonempty
label. Thus at most two positions carry labels, picked from a
countable set. A finite ordered list of marks on a countable model
has countably many possible positions, including repetitions. This
proves countability.

For measurability, the neighbors in $P_K$ admit two partial Borel
functions by Lusin--Novikov. One can order the two neighbors
arbitrarily by a fixed Borel linear order on the ambient space.
Every prescribed finite walk now has Borel tests for existence,
repetitions, labels, and equality with specified marked vertices.
Connectivity in $P_K$ is a countable union of these tests. Finite
paths and cycles are recognized by finite walks checking the
neighbors at every visited vertex, including endpoint conditions.
On an infinite component the existence of an endpoint is a
countable union over walks. When there is an endpoint it is unique,
and its label and distances to the marks determine the marked
type. With no endpoint, use the first mark as origin on a two-way
infinite path, testing both orientations of the walk. Without marks
all such components have the same type. Each description uses only
countably many Borel operations and gives the uniform assertion.
\end{proof}

\begin{proposition}\label{orbitlow}
For fixed $K$ the subgroup fixing $D_K$ pointwise has at most
countably many orbits on every finite power of the extreme set.
Each is Borel.
\end{proposition}

\begin{proof}
For an ordered tuple record each entry in $D_K$ by its actual index.
Partition the remaining positions by the component of $P_K$
containing them. Record each such component with its labels and
the ordered list of its marked entries. This data takes countably
many values, and all fibers are Borel by Lemma~\ref{types}.

The data determines the orbit. Matching two tuples supplies a
bijection between the two finite collections of used components
preserving type, with an isomorphism of marked components in each
case. Within any unmarked type the finite partial bijection of the
component set extends to a permutation. For example, close each
open chain of this finite partial bijection into a cycle and fix
the remaining unused components. On the newly specified pairs
take any label-preserving isomorphism. The resulting graph map,
extended by identity on $D_K$, respects every edge, including
those to branch vertices, and its inverse does as well. Invoke
Lemma~\ref{recover}.
\end{proof}

The full group can merge some of these orbits. Every resulting
orbit is still a countable union of Borel sets. This proves the
orbit part of Theorem~\ref{low} in dimension three. In dimension
two the boundary graph of point vertices and segment edges has
degree at most two. Indeed, parametrize the boundary by the circle.
The relative interior of an edge gives an open arc, and distinct
edges leaving the same point cannot both start on the same side
of that point. The same argument on paths with no branch vertices
works, and the only further elements of the order are the empty
face and the body. Dimensions zero and one are finite cases.

\begin{corollary}\label{invariantlow}
Every invariant subset of $(\ext K)^r$ in dimensions at most three
is Borel. This includes invariance under the stabilizer of a fixed
finite tuple in place of the full group.
\end{corollary}
\begin{proof}
In the first case take the union of the orbits contained in the set.
For the stabilizer of a fixed tuple, take the corresponding sections
of full-group orbits on the concatenated tuples.
\end{proof}

This conclusion is about invariant sets. An individual permutation
of a large family of identical components can still have an arbitrary
graph on those components. For instance on a strictly convex body
with uncountably many extreme points, all permutations occur even
though the orbits of finite tuples are described solely by equality.

\subsection{Counting components when the body varies}

We recall our conventions for projective complexity. A set in a
standard Borel space is analytic, or $\sig^1_1$, if it is a projection
of a Borel set with a real witness. Its complement is coanalytic,
or $\pig^1_1$. A projection of a coanalytic set is $\sig^1_2$,
and a set both in $\sig^1_2$ and its dual belongs to $\del^1_2$.
Continuing gives the projective hierarchy. Equivalent closed-tree
representations and the perfect set theorem for analytic sets are
given in \cite[Chapters II--III]{Kechris}. We give some direct
details of the use of the perfect set theorem here.

Let $t$ range over the countable unmarked component types of
Lemma~\ref{types}, with all graph and label information retained.
Write $m_t(K)$ for the number of components of type $t$. Use the
alphabet
\[
 \N\ \cup\ \{\aleph_0,2^{\aleph_0}\}.
\]
These are the only possibilities. Indeed each component is countable,
and if the set of vertices of type $t$ is uncountable it has size
continuum by the perfect set theorem. Its partition into countable
nonempty sets then has continuum many parts by cardinal arithmetic.
Conversely continuum many such parts imply uncountability.

\begin{lemma}\label{card}
The following predicates on $K$ are analytic uniformly in the type
and numerical parameter.
\[
 m_t(K)\ge j\quad (j\in\N),\qquad
 m_t(K)=2^{\aleph_0}.
\]
\end{lemma}
\begin{proof}
For the first test choose $j$ vertices of the type in pairwise
distinct components. The condition on the chosen vertices is
Borel by the walk description. For the second, the set
$B=\{(K,v):v\text{ has type }t\}$ is Borel. For a Borel subset
of a product of Polish spaces, uncountability of a vertical section
is analytic. We recall the witness to this assertion.

Write $B$ as the projection of a closed set $D$ with an additional
Baire-space coordinate, using Polish ambient spaces and including
the Borel domain restrictions in the predicate. Fix $K$ with
uncountable section. Build a binary scheme of open boxes in
the product of vertex and witness spaces. In each box retain
uncountably many different first coordinates of points of $D_K$
(here $D_K$ denotes the section of $D$ only within this proof).
Given an uncountable projection there are two different condensation
points in it, since a countable basis covers its non-condensation
points by countably many countable sets. Choose separated smaller
first-coordinate neighborhoods with disjoint closures, then refine
each product using a countable basis to a box still with uncountable
projection, of sufficiently small diameter and with closure inside
the previous box. Use complete metrics and diameters tending to
zero. Along each infinite binary sequence the nested boxes give
a point of $D_K$ by closedness. This supplies a continuous map from
$\C$ into the section with injective first-coordinate map.

Conversely such a map witnesses uncountability. Existence is analytic. A continuous map on compact Cantor space into the complete separable
product is coded in the uniform topology by one real. Containment
in the closed section can be tested on a fixed countable dense
set. Injectivity in the first coordinate is equivalent to positive
minimum separation on each compact set of pairs of arguments at
distance at least $2^{-n}$. These are Borel tests on the proposed
map. This also explains the uniformity of the second predicate.
\end{proof}

For clarity the witness uses injectivity on vertex coordinates.
We do not seek a continuous transversal for the component relation.
The passage from vertex cardinality to component cardinality is
made only in the uncountable case.

\begin{proposition}\label{isoupper}
Abstract face-order isomorphism of pairs of three-dimensional bodies
is $\del^1_2$.
\end{proposition}
\begin{proof}
Keep the colored graph on branch indices and the multiplicity list
$(m_t)_t$. Two such descriptions yield isomorphic graphs exactly when
some bijection of the branch sets preserves their colored graph and
carries the multiplicity lists to one another by relabeling. Necessity
follows from invariance of degree. For sufficiency, use the bijection
on the branch sets and match components of each type with their
relabelled counterparts. The label condition ensures that extending
these component isomorphisms adds exactly the required edges to the
branch sets. This is an abstract argument using choice, and does not
require Borel maps on the components. By Lemma~\ref{recover} the
description therefore decides face-order isomorphism.

Given correct multiplicity lists, existence of a suitable index
bijection is analytic. Its graph is a real, and verification uses
only the countable colored graphs and the lists. Finite branch sets
and the empty set are allowed by recording the actual domains of
the partial enumerations. Types naming nonexistent branch indices
can be ignored. With the lists as additional data, failure of the
bijection condition is coanalytic.

To dispense with the lists, guess a real recording the yes and no
answers to all tests of Lemma~\ref{card} for both bodies. For all
yes answers guess analytic witnesses in a single real. Correctness
of all no answers is coanalytic. These tests determine each list
uniquely by the finite thresholds and the continuum flag. For
isomorphism guess the bijection as well. The remaining condition
is coanalytic, giving a $\sig^1_2$ test. For nonisomorphism guess
the same answers and witnesses and require failure of the bijection
condition. This is again a projection of a coanalytic test. The
two guesses cannot certify opposite outcomes because all answers
are required to be correct. This proves the proposition.
\end{proof}

This completes Theorem~\ref{low}. The distinction between the two
parts of its proof is useful. The orbit result fixes a body once,
and any grouping of the countable list of marked types still gives
Borel sets. In the comparison problem the multiplicity lists vary
with the bodies. We must verify both positive and negative answers
to countably many analytic questions before applying the countable
graph comparison.

\section{A universal closed game on reals}\label{games}

In this section $X$ is a Polish parameter space. The move space
$\M=\N\times\C$ has a clopen basis of sets fixing the integer and a
finite binary prefix. A move outside a prescribed basis element may
still have the same integer and agree on arbitrarily many other bits.
This topology on moves, and the fact that moves are observed in their
entirety, are separate parts of the game definition.

\subsection{Coding loss}

A finite history of $t$ full rounds is
$s=((a_i,b_i))_{i<t}$, with $a_i,b_i\in\M$. A strategy for II is a
function on the disjoint union
\[
 \mathcal H=\coprod_{t\ge0}(\M\times\M)^t\times\M
\]
with values in $\M$. It is evaluated at $(s,a_t)$. No requirements
are imposed on its values at histories inconsistent with its previous
replies. When considering definability we always specify a function
on all of $\mathcal H$.

Enumerate a clopen basis $(O_j)_{j\in\N}$ on the play space using
rectangles that constrain only finitely many initial rounds. Use
exact integers and finite binary prefixes at the positions specified,
and include the full space. Use a recursive enumeration in which
each rectangle has infinitely many effectively available indices,
for example a pair consisting of a rectangle number and a padding
number. For $x\in\C$ player II loses just on the open set
\begin{equation}\label{openset}
 \mathcal U_x=\bigcup_{x(j)=1}O_j .
\end{equation}
Let $W$ be the set of codes $x$ for which II has a winning strategy.
This belongs to $\Gamma(\C)$ since membership in the joint losing
set is open. For a history of length $t$ declare a loss detected
if some $j<t$ with $x(j)=1$ has all its tests within these rounds
and they pass. Detection is persistent under extension and is clopen
in the code and the history for fixed $t$. Its finite tests can be
computed from $t$. Every actual loss is detected at some positive
finite depth, including a loss independent of all moves.

\begin{lemma}\label{universal}
$W$ is complete for $\Gamma$. There is a set $U\in\Gamma(\C^2)$
whose sections are precisely the sets in $\Gamma(\C)$. There is
also a computable continuous function
\[
 q:\C^3\longrightarrow\C
\]
such that every $R\in\Gamma(\C^2)$ has some fixed real $r$ satisfying
\[
 (z,w)\in R\quad\Longleftrightarrow\quad q(r,z,w)\in W .
\]
\end{lemma}
\begin{proof}
For a closed payoff over $\C$, the open losing set is a union of
products $D_i\times O_{j_i}$ with $D_i$ cylinders in $\C$. Use a
different copy of the rectangle for each $i$. Its bit in the output
code at parameter $z$ is the indicator of $z\in D_i$. All unused
bits are zero. The output is continuous and the game is unchanged
for each $z$.

Alternatively list \emph{all} products of parameter cylinders and
play rectangles. Let a real code select the ones to use. The losing
set is open jointly in the code, parameter and play. This gives $U$.
For two parameters enumerate the triples
$D_i\times D'_i\times O_{j_i}$ in a fixed effective order. Assign
the $i$th one to the rectangle slot $(j_i,i)$ in the enumeration
of \eqref{openset}. The bit there is
\[
 r(i)\,\mathbf 1_{D_i}(z)\,\mathbf 1_{D'_i}(w)
\]
and slots $(j,i)$ with $j\ne j_i$ receive zero. This is the desired
$q$. In particular the complexity of the arbitrary payoff is
carried by the choice of $r$, and the procedure producing a game code
needs no test about winning.
\end{proof}

\subsection{Closure properties}

It is useful to have the closure arguments in a form which does
not appeal to any game comparison theorem. A strategy winning one
game may depend arbitrarily on a real selected before that game
starts. It is in passing from separate strategies to one function
of the selection that we use the axiom of choice.

\begin{proposition}\label{closure}
The class $\Gamma$ is closed under continuous preimages, countable
unions and intersections, and both existential and universal
quantification over a Cantor real. It contains every Borel set, is
closed under Borel preimages between Polish spaces, and admits
quantification over Baire reals.
\end{proposition}
\begin{proof}
Continuous preimages follow by substitution in the payoff. For
countable union let II choose the index with the integer component
of the first reply. Ignore the first move by I and the binary
component of the reply. Then play the indicated game. The payoff
is closed since each index specifies a clopen piece of the initial
round. If the combined game is won, fix a particular ignored move by
I. The response gives an index and a winning continuation there.
Conversely II can choose any winning index from the outset.
For intersection use the integer component of I's initial move and
ignore II's initial reply. A winning strategy gives a winning
continuation for every index. In the other direction choose one
strategy per index.

For an existential real use II's first binary component in place
of the integer and continue with the closed payoff in the original
parameter and this extra argument. This is closed by continuity.
The universal operation uses I's component. The same reasoning
with ignored moves applies.

Closed sets are tested by payoffs independent of moves, and open
sets in a metric space are countable unions of closed sets.
Consequently sets belonging to $\Gamma$ together with their
complements form a $\sigma$-algebra containing the open sets. In
particular all Borel sets belong to $\Gamma$.

To quantify over $\B$ use the continuous surjection from the
$G_\delta$ subspace of binary sequences with infinitely many zeros
which reads lengths of successive runs of ones. To justify the
domain convention, for a relative closed payoff on a parameter
subspace one may take its closure in the ambient product. The
sections at parameters in the subspace are unchanged. Intersect
the resulting winning set with the Borel validity condition for an
existential witness, or add all invalid parameters for a universal
one. This proves the Baire-space assertion.

Every nonempty Polish space $Y$ is the continuous image of $\B$.
One construction uses successive countable covers by nonempty
open sets with closed refinements inside the previous set and with
diameters tending uniformly to zero in a complete metric. Repeat
members when necessary. The limit point along a branch gives the
surjection $\pi$. For a Borel map $f:X\to Y$ and $A\in\Gamma(Y)$
we have
\[
 x\in f^{-1}(A)
 \ \Longleftrightarrow\
 \exists b\in\B\ \bigl(f(x)=\pi(b)\ \land\ \pi(b)\in A\bigr).
\]
The equality test is Borel and the other factor a continuous
preimage. This proves Borel substitution. The empty target case is
immediate.
\end{proof}

In particular $\Gamma$ can be used on standard Borel spaces without
ambiguity by using Borel realizations in Polish spaces. Below $\ext K$
is itself Polish since it is $G_\delta$ in the compact body. Restricting
attention to extreme points or viewing an orbit as a subset of
Euclidean space gives the same membership result, by the relative
payoff argument.

\subsection{A strict separation}

We use $\sigma$-projective in the sense of the smallest class
containing the Borel sets and closed under countable unions,
complements and real projections, on finite products of real spaces
with standard coding. This is the closure used in \cite{AMS}.
The usual projective sets belong to this class, since any individual
one uses only finitely many iterations of projection and complement
from a Borel predicate.

\begin{proposition}\label{beyond}
The complement of $W$ does not belong to $\Gamma$. Thus $W$ is
not $\sigma$-projective. The same separation holds for every
$\Gamma$-complete set on a Cantor space or Polish space.
\end{proposition}
\begin{proof}
The sets in $\Gamma$ whose complements are in $\Gamma$ contain the
Borel sets and have all the indicated closure properties, by
Proposition~\ref{closure} and De Morgan duality. Suppose
$\C\setminus W$ belonged to $\Gamma$. Identifying $\C^2$ with
$\C$ by interleaving, completeness in Lemma~\ref{universal} would
give $\C^2\setminus U\in\Gamma$. Hence
\[
 D=\{x:(x,x)\notin U\}
\]
would be in $\Gamma$ by continuous substitution. Choose $a$ with
$D=U_a$. Then $a\in D$ if and only if $a\notin D$, a contradiction.
The same preimage argument applies to a complete set on any indicated
domain.
\end{proof}

The diagonal argument uses arbitrary real parameters in the universal
sections. It therefore excludes a definition even after naming
countably many fixed reals, since those can be combined into one
parameter.

\subsection{A fixed-point description of play}

Here is another way to see the recurrence used later. For fixed $x$
let $S$ be the set of all finite histories of full rounds. On its
power set put
\[
 \Psi(D)=\{s:\text{no loss detected at }s,\ 
             \forall a\in\M\ \exists b\in\M\
                    s\cat(a,b)\in D\}.
\]
This operator is monotone. Its greatest fixed point consists of the
histories from which II can win. Indeed, the winning histories form a
postfixed set, meaning $D\subseteq\Psi(D)$. For any postfixed set
choose a reply for each pair $(s,a)$ with $s\in D$ that stays in
$D$. Every play following the choices avoids detection and therefore
wins. The union of postfixed sets is postfixed, and applying $\Psi$
once to it gives another postfixed set, proving equality. This is
the power-set case of the lattice fixed point theorem
\cite{Tarski}.

The fixed-point observation identifies a direction of proof that
needs care for infinite trees. Showing only that a collection of
isomorphic pairs satisfies a local recursive condition puts it
\emph{inside} the winning set. To obtain the reverse containment
we will construct compatible bijections at every finite depth
from an actual strategy.

\section{Two rooted trees for one game}\label{trees}

An isomorphism between rooted trees always preserves the root and
colors. All trees here have vertices at finite depths. The branching
can have size continuum. The labels used as colors are countable,
so the color of a vertex never directly specifies an arbitrary real.

\subsection{Indexed and unindexed children}

We will attach a family $(T_r)_{r\in\C}$ to a vertex in two different
ways. In an \emph{indexed list} put one intermediate child at each
index $r$. This child has the root of $T_r$ as a child. It also has
one additional leaf for each $j\in\N$ of color $(j,r(j))$ from a
reserved palette. The intermediate children have one common color
and their leaf colors are disjoint from all structural colors. Thus
a parent-preserving isomorphism between two such lists has to compare
$T_r$ at exactly the same index $r$. For $r\in\M$ add an extra leaf
of a color recording the integer coordinate. The rule works on
finite products of these spaces by recording the coordinate number
as well.

In an \emph{unindexed collection}, attach the child roots directly,
with no leaves recording their addresses. The address of a copy is
used in constructing the tree, but does not restrict a rooted
isomorphism between collections. In particular if two child types
are isomorphic, any bijection between their sets of copies can be
used, once isomorphisms between the paired copies are supplied.

Here is a finite instance of the difference. Suppose $T_r$ is a
single vertex of one color when $r\in D$ and a single vertex of
another color otherwise. An indexed list determines $D$ exactly.
An unindexed collection records only the two cardinalities. Giving
each child continuum many copies and adding continuum many children
of the second type reduces the test to whether $D$ is nonempty.
The infinite construction uses an unindexed choice followed by a
new indexed list to ensure that the chosen move is tested against
its own continuation.

\subsection{Definition of the two trees}

Fix a game code $x$. For every finite history $s$ define rooted
trees $A_s,B_s$ as follows. The dependence on $x$ is suppressed.
If loss has been detected, $A_s$ and $B_s$ are single vertices
of two different terminal colors. Otherwise give them a common
root color and at each root place an indexed list over $a\in\M$.
At index $a$ attach a collection vertex on each side. The vertices
have one common collection color. Their children are unindexed
and given by the following rules.
\begin{enumerate}
\item On the $A_s$ side, for every $b\in\M$ put a Cantor space of
copies of $V_{s,a,b}$, and put also a Cantor space of copies of
$U_{s,a}$.
\item On the $B_s$ side put just the Cantor spaces of copies of
$V_{s,a,b}$, one such space for each $b$.
\end{enumerate}
The roots of $U_{s,a}$ and $V_{s,a,b}$ have one common color.
Each carries an indexed list over $c\in\M$. The continuation at
that index is
\begin{equation}\label{continuations}
\begin{array}{c|cc}
 &c=b&c\ne b\\ \hline
 U_{s,a}   & A_{s\cat(a,c)} & A_{s\cat(a,c)}\\
 V_{s,a,b} & B_{s\cat(a,c)} & A_{s\cat(a,c)} .
\end{array}
\end{equation}
The first line is independent of $b$. No mark in $V$ singles
out the changed index except the tree substituted there. The
parameter indexing a copy in an unindexed collection contributes
no color.

Specifically, take vertices to be all finite legal addresses starting
at the chosen root. An address records the successive instructions
and parameters for taking children. At each invocation of a history
tree, the history used is determined by previously chosen parameters.
The loss test occurs before allowing any further continuation at
that root. Each application of \eqref{continuations} increases the
address length by a positive integer. Thus finite addresses define
the trees unambiguously without any transfinite recursion. Distinct
occurrences of the same instruction tree have distinct root
addresses. There is no vertex representing the limit of a branch.

\begin{lemma}\label{match}
For a fixed history $s$, $A_s$ and $B_s$ are isomorphic if and
only if II can win from $s$.
\end{lemma}
\begin{proof}
Suppose an isomorphism is given. Loss has not been detected because
the two terminal colors are distinct. Upon the move $a$ the
corresponding collection vertices are matched by the indexed list.
Select the all-zero copy of $U_{s,a}$ on the left. Its image on the
right is a copy of $V_{s,a,b}$ for some $b$. Use this $b$ as II's
reply. At index $c=b$ of the two new lists, the restricted map is
an isomorphism
\[
 A_{s\cat(a,b)}\longrightarrow B_{s\cat(a,b)} .
\]
Continue with that map. Along every resulting play detection is
impossible at every finite stage. By the test of Section~\ref{games}
this is a winning strategy.

For the other direction fix a winning strategy. At a history reached
in the construction and at a first move $a$, let $b$ be its reply.
For $c\ne b$ match each copy of $V_{s,a,c}$ to the corresponding
copy on the right by its natural identification. For the remaining
children, denoting a copy address by $w\in\C$, use the bijection
\begin{align*}
 (V_{s,a,b},w)&\longmapsto(V_{s,a,b},0\cat w),\\
 (U_{s,a},w)&\longmapsto(V_{s,a,b},1\cat w).
\end{align*}
The first line uses the identification of the entire descendant
trees. On the second line use the identification at every index
except $b$. At $b$ apply the same prescription with the extended
history and the same strategy. In particular there is no need for
a winning continuation at any of the other, possibly losing,
histories where identical trees were matched.

A vertex at finite depth passes through at most finitely many
recursive calls. On such a vertex the prescription defines a
unique image. At each matched parent it gives a bijection on the
children and preserves their colors, including all index leaves.
Induction on depth therefore gives bijections of the finite-depth
levels compatible with taking parents. Their union is the required
tree isomorphism.
\end{proof}

The use of continuum many copies can be replaced here by countably
many copies and an even-odd matching. The displayed choice gives a
particularly simple decoding on Cantor coordinates. In either case
the reply $b$ itself still ranges over $\M$.

\subsection{Strategy extraction with regularity}

Equip the tree addresses with the Borel structure of their finite
instruction sequences and real parameters. This is a countable
disjoint union of Borel subsets of finite products of the move
spaces. All equality decisions in the construction are Borel. The
topological presentation in the next section will induce exactly
this measurable structure.

\begin{proposition}\label{strategy}
The two constructions in Lemma~\ref{match} preserve Borel regularity
in both directions. They also preserve the property of having a
projective graph, without a claim about the exact projective level.
\end{proposition}
\begin{proof}
We give the details for histories starting at the empty history.
For extraction from a map, we need only its values on explicitly
addressed vertices. For a sequence of first moves, keep the two
current history-root addresses and the replies made so far.
The next queried address is obtained by adjoining the indexed child
for the next first move, the collection vertex, and the all-zero
$U$ copy. Decode the answer's parent position and its $V$ index.
The two new history-root addresses are obtained by following the
lists at that index. The algorithm is a finite sequence of Borel
address operations and evaluations of the map. For a history with
specified previous replies verify that these coincide with the
extracted ones before using the next reply. If a discrepancy occurs,
return a fixed default move. This defines a full Borel strategy
when the map is Borel.

For construction from a strategy, follow the input vertex's finite
address. In the part of the recursion using the strategy, evaluate
it at the indicated first moves and prefix the copy bits as above.
Once an identification of identical trees is made, copy all
remaining address instructions. For the inverse, at a collection
position first recover the strategic $b$. If the target $V$ index
is different, use the natural identification. Otherwise use the
leading bit to undo the bijection, continuing recursively only for
a leading one and the $b$ continuation. These are again finite
Borel instructions on each finite address.

For projective graphs, a sequence of calls of input-dependent
finite length deserves more care. Fix a projective definition of
the graph of the supplied total function. A finite trace of the
algorithm can be coded by one real recording all queries and
answers, visited vertices and branch decisions. Every step except
a function evaluation has a Borel test. Require that each
query-answer pair belong to the fixed projective graph. This is
a single projective condition, since quantification over the
finitely many indices of a coded list uses only number quantifiers.
Equivalently one can combine the witnesses for each block of real
quantifiers across a finite list. All branch decisions, including
failure of consistency of earlier replies, are tests on the trace's
actual values. The graph of the resulting operation is obtained by
existential quantification over the trace with the indicated output.
Totality and uniqueness of the queried values ensure that this
definition gives exactly the desired function. The argument works
for either direction of construction.
\end{proof}

\section{From real addresses to compact incidence}\label{compact}

To apply Theorem~\ref{geom} we need a closed family of pairs and
singletons with an effective compact name. The graph on literal
addresses need not be closed in a product of the displayed real
spaces. For instance the exception $c\ne b$ in
\eqref{continuations} is open and can disappear in a limit. We
resolve this by changing the topological presentation. The
presentation will preserve all abstract graph isomorphisms and
the measurable structure of the addresses.

\subsection{Compact pieces and one added vertex}

Call a block a clopen subset of a finite power of $\C$, allowing the
zeroth power (a singleton). A finite union of cylinder boxes is
specified as its description. A sequence of blocks is effective if
these descriptions can be computed from the indices. An empty
block presents no problem. A compact relation between two blocks
is given effectively if we can determine which pairs of prefix
boxes of any specified finite depth meet it. This is equivalent
to a compact name with a separate indication of the empty case
in the prefix metrics.

\begin{lemma}\label{blocks}
Let a simple graph with countably many vertex colors have an
effective countable partition into blocks with computable color
per block and uniformly effective compact adjacency between each
two blocks, including within a block. Assume there is at least
one vertex. There is a compact subset $X$ of $[0,1/4]$ and a
computably compact family of its singletons and unordered adjacent
pairs with the following properties.
\begin{enumerate}
\item The graph represented by the pairs has no isolated vertices.
Its isomorphisms recover the original colored graph
isomorphisms by restriction, and every original colored isomorphism
extends.
\item Original vertices are Borel identifiable in the presentation
by their addresses. The encoding and decoding are Borel. A Borel
isomorphism of original graphs in both directions extends with
the same property. The corresponding statement holds for
projective graphs.
\item If an original block is a full Cantor space, its image is a
computably embedded Cantor space.
\end{enumerate}
The construction is uniform in the block descriptions.
\end{lemma}

\begin{proof}
First adjoin two isolated vertices with two new reserved colors, in singleton blocks. Assign distinct even positive integers $d_j=2j+2$ to the color
numbers $j$. At each vertex of color $j$ add exactly $d_j$
private leaves, then forget colors. Each new family of leaves
can use a separate copy of the original block for each leaf
position, with the diagonal for adjacency to the original.
The new graph still has effective blocks. Only the private leaves have degree one. Counting neighbors of degree one at each original vertex recovers its color.

Enumerate all blocks, including leaf blocks, under distinct natural
numbers. Use an explicit computable numbering with empty positions
allowed. At block $i$ interleave the finitely many binary coordinates
as the tail of the sequence beginning with $1^i0$. For a
zero-dimensional product consisting of a singleton use the all-zero
tail. Adjoin
\[
 h=1^\infty
\]
and join $h$ to every other vertex. It is the unique universal
vertex. Each original vertex misses the private leaves of the other original vertices, including at least one reserved vertex. Every leaf misses another leaf. These reserved
vertices cause no ambiguity under any color-preserving map.

The space of sequences so obtained is closed. A convergent sequence
with a limit off $h$ eventually stays in one block. Within that
block the allowed tails form a compact set. A sequence leaving
all initial blocks has limit $h$. For the same reason the
singletons and unordered pairs form a compact family. A limit with
both endpoints off $h$ is accounted for by compactness of the
relations in fixed blocks, or is a singleton. A limit with one
endpoint $h$ is a star edge or the singleton at $h$.

For explicit control, discard all blocks with index at least $s$.
Every discarded point can be replaced by $h$ at distance at most
$2^{-s}$ in the prefix metric. An edge with one discarded endpoint
has a star edge as replacement, and one with two has the singleton
at $h$. All replacements are genuine members of the full family.
For the remaining finitely many blocks and block pairs, compute
prefix approximations for their vertices and edges. Also include
their star edges. This gives arbitrary Hausdorff accuracy without
testing whether any given point has a neighbor in the discarded
part. Finally use the embedding
\[
 \iota(z)=\frac14\sum_{i\ge0}2z(i)3^{-i-1}.
\]
The positive gaps between the two successor cylinders give a
computable inverse on the image. Prefix error tends to zero with
an explicit geometric bound.

An abstract isomorphism must preserve $h$. Delete it and read the
leaf counts, discarding the two reserved colors. This recovers the
original colored isomorphism. Conversely extend by matching private
leaves of the same index and respecting the reserved vertices and
$h$. All address operations are Borel on the countable union of
blocks. Extension uses a countable case distinction with uniform
tests and one call of the given map per original vertex or leaf.
The trace argument of Proposition~\ref{strategy} applies to
projective graphs. Restriction is Borel substitution in the given
graph. Finally the encoding of each full Cantor block has computable
inverse by reading its tail.
\end{proof}

\subsection{Uniform tests for the address relations}

We describe explicitly how to meet the block hypotheses. A
finite address uses instructions from a countable alphabet, finitely
many ordinary integers and a finite ordered tuple of reals.
The graph may include both parent-child links and links defined
by additional conditions.

\begin{lemma}\label{tests}
Suppose the following instructions are effective.
\begin{enumerate}
\item With integer data fixed, all tests for validity of a vertex
and its color are finite Boolean combinations of finite bit tests
and equalities or lexicographic comparisons of its real coordinates.
The possible colors can be listed in finitely many cases per fixed
integer data.
\item Adjacency of vertices with fixed integer data is specified
by such a Boolean combination on the combined coordinates, with
a finite description produced from the integer data.
\end{enumerate}
The graph can be presented in the form of Lemma~\ref{blocks}, after
subdividing edges by vertices of a fresh color if necessary.
Original isomorphisms correspond bijectively to isomorphisms of the
colored subdivisions. All address changes and the subdivisions
preserve Borel regularity and projective graphs in both directions.
\end{lemma}

\begin{proof}
For each fixed finite list of reals record the equivalence
relation of equality on its positions. Use one free coordinate
per equivalence class, ordered by least position. For each pair of
different classes record the least position at which the bits
differ. The consistency of these finitely many decisions is a
clopen test on the remaining free coordinates, by requiring
agreement up to that position and disagreement there. A
lexicographic comparison also uses just these bits. With the
additional finite bit tests, and with the color fixed, the allowed
addresses in this case therefore form an effectively described
clopen block. These blocks are disjoint since all first disagreements
are uniquely determined.

For edges one can apply the same description to a pair of blocks,
now also recording equality and least disagreements \emph{across}
the two addresses. To avoid two orders of the same unordered
pair, use a fixed ordering of the block indices, and within one
block lexicographic order on a fixed interleaving of its coordinates.
This order is decided by the first disagreements already recorded.
The result is a block per case of the edge test. Use its points as
new subdivision vertices, one per edge. Connect each to the two
original endpoints, with no direct edge between the latter.
The two endpoint maps in a case are just coordinate selections and
duplications to fixed original blocks. Their graphs are computably
compact. Indeed testing any finite prefix condition on either
graph reduces to clopen feasibility on the source block. For each
pair of blocks of the subdivided graph only the two endpoint maps
of a single edge block can contribute to adjacency. This last
fact prevents a countable union of compact cases from being treated
incorrectly as compact.

The new color forces subdivision vertices to be preserved. Their
two neighbors determine them uniquely because the graph is simple.
Thus there is a unique extension over the subdivision by taking
images of endpoints, and restriction recovers every original
isomorphism. Reading or forming the finite address decisions is
Borel. Extension over a subdivided edge needs just two applications
of the original map followed by encoding of the unique edge, so
the regularity assertions follow.
\end{proof}

A finite bit test here may use indices computed by any terminating
algorithm on the integer data. Conditional instructions can also
branch on previously read bits in a finite decision tree. In
particular the loss test of Section~\ref{games} with its current
round count can be incorporated. For the function $q$ of
Lemma~\ref{universal} any fixed finite list of its output bits
is a computable finite list of tests on input prefixes and the
parameter bits. This is all that will be required for the games
with variable parameters.

\begin{example}
Consider the relation $r\ne s$ on two copies of $\C$. It is a
union of clopen cases specified by the first different bit. The
direct adjacency graph between the two blocks would fail closedness
at every pair of equal addresses in the different copies. In the
subdivision, a sequence of such edges with first disagreement
tending to infinity has its intermediate vertices leaving every
finite collection of blocks. At the compactification point the
two incident edges are replaced in the limit by star edges.
Deleting the unique universal vertex restores exactly the
subdivided relation. No equal-address edge has been added.
\end{example}

\subsection{Transfer to a body}

\begin{proposition}\label{transfer}
For a colored graph satisfying Lemma~\ref{tests}, there is a
computably compact body in $\R^4$ in which the original vertices
are represented by extreme points. On those points the action of
the face-order automorphism group induces exactly the original
colored automorphism group. Every original automorphism which
is Borel in both directions, or has projective graph, has an
extension with the respective property. Restriction also preserves
these properties. The same existence equivalence for arbitrary
abstract isomorphisms holds between two graphs and their bodies.
\end{proposition}

\begin{proof}
Apply the two preceding lemmas and Theorem~\ref{geom} with $k=2$,
using \eqref{body}. The extreme points on the marked curve
correspond to the compact vertex space just constructed. Each has
a neighbor. All other extreme points are isolated in the edge
graph by Corollary~\ref{extras}. The two sorts are therefore
intrinsic to the abstract graph.

In this body, distinct atoms are adjacent if and only if they have
a common proper upper bound. Every such upper bound is the segment
of those atoms. Thus any graph isomorphism extends uniquely over
the segment faces and the greatest and least elements. Conversely
the induced map on atoms of an order isomorphism is a graph
isomorphism. The extra isolated points of two bodies have the
same cardinality, so they can be matched arbitrarily. For
automorphisms of a fixed body they can simply be fixed.

The compact set of marked vertices is Borel and the curve inverse
is the first coordinate. Each address block is Borel within that
set. Its direct and inverse address maps are Borel. Extend over
all other marked vertices as in the preceding lemmas and use
identity on the Borel complement in the extreme set. This proves
the two regularity assertions for a fixed body. The reduction of
an isomorphism between different bodies by restriction has the same
regularity property since only the specified blocks need be read.
\end{proof}

\section{A single orbit and its regularity}\label{orbit}

Having a separate pair of trees for each game does not yet give a
single orbit with the desired properties. In particular it would be
incorrect to compare $B_\varnothing$ at every code with
$A_\varnothing$ at one arbitrarily chosen code. The latter can
depend on the game even when the two sides at its own code are
isomorphic.

\subsection{One comparison component}

Display the code explicitly by writing $A^r_s,B^r_s$ for the trees
in Section~\ref{trees} evaluated at $r$. Construct a colored rooted
tree $H_*$ with an indexed list over all $r\in\C$. At $r$ put the
tree $A^r_\varnothing$. For $x\in\C$ construct $H_x$ from the
same prescription except for the substitution
\[
  A^x_\varnothing \ \longmapsto\ B^x_\varnothing
               \qquad\text{at index }x .
\]
Give $H_*$ and all $H_x$ one common exclusive root color. Use
exactly one copy of each of these components, with no links between
components. Denote the resulting colored graph by $G^0$ and the
component roots by $o_*,o_x$.

\begin{lemma}\label{orbitcalc}
In $G^0$,
\begin{align*}
 o_* \sim o_x&\quad\Longleftrightarrow\quad x\in W,\\
 o_x \sim o_y&\quad\Longleftrightarrow\quad
       x=y\ \text{ or }\ (x\in W\ \text{and}\ y\in W).
\end{align*}
The symbol $\sim$ denotes the orbit relation for colored graph
automorphisms. In the first comparison there is a witnessing
automorphism Borel in both directions if and only if II has a
Borel winning strategy. The same equivalence holds for functions
with projective graph.
\end{lemma}
\begin{proof}
A map of roots must take the whole connected component of the
source to the target component. The rootedness forces preservation
of parents by distance from the root. Every index in the top list
is fixed by its colored leaves. For $H_*,H_x$ this forces the
comparison of $A^x_\varnothing$ and $B^x_\varnothing$, which
by Lemma~\ref{match} requires $x\in W$. Given a winning strategy,
map that pair by the construction there and use the specified
identifications at all other indices. Exchange the two components
by this bijection and its inverse and fix all other components.
The second assertion follows by checking the two exceptional
indices when $x\ne y$. Alternatively, after necessity both roots
can be moved to $o_*$.

For the last assertions, the restriction to the exceptional index
is Borel in the addresses of the pair, with the code treated as a
fixed parameter. The extraction in Proposition~\ref{strategy} applies
to this restriction. Conversely the component exchange uses the map
there, its inverse and the ordinary equality test on the index $x$.
An inverse has projective graph when the forward map does, by
swapping coordinates. The construction in the Borel case gives the
inverse explicitly.
\end{proof}

Here and below the orbit of $o_*$ can be read inside the set of
roots. No additional vertices share the root color. In particular
its image in the full body will have an upper bound in the same
pointclass as the lower bound on the roots.

\subsection{Verification of the finite address conditions}

We give the verification in detail for the infinite part of the
construction. The use of test labels on wrappers and of unlabelled
choices in the same tree makes it important that auxiliary
information never become an additional color.

An address starts with a choice of the distinguished component or
an ordinary component with real parameter $x$. At its first
indexed list an index $r$ is chosen freely. A child of this list
can terminate at a bit label or proceed to the prescribed tree
root. In an ordinary component the decision between $A$ and $B$
uses the equality $x=r$. At any subsequent history root the
construction needs the following data already supplied along
the address.
\begin{enumerate}
\item the game code $r$,
\item a finite sequence of recorded moves $(a_i,c_i)$ for the
continuations which led to this root,
\item the side $A$ or $B$ of the current comparison.
\end{enumerate}
At this history use the detection test of Section~\ref{games}.
If play continues, a new move $a$, any $V$ index $b$, a copy
index $w$ and a continuation index $c$ are chosen as required
by the instructions. Label leaves can again be described by
their bit positions or by their integer tests. A recursive call
records $(a,c)$, and its side uses \eqref{continuations}, decided
by equality of the integer and binary parts of $c,b$ when applicable.
The $U$ case has no such $b$. Instructions for leaving an unindexed
collection do not add labels recording a copy index.

Each finite address therefore has validity and color determined
by a finite collection of bit tests and equalities once the
integer choices have been specified. The number of demanded
decisions on a path is finite even though the entire tree can
have infinite branches. To test adjacency, check whether one
address is obtained by adding one child instruction to the
other. Equality of all previously given parameters is a finite
list of integer or real equality tests. The block construction
of Section~\ref{compact} therefore applies to $G^0$. In particular
the roots $o_x$ can occupy one full Cantor block with no comparison
conditions on $x$, and $o_*$ can occupy a separate computable
singleton block.

\begin{proposition}\label{oneorbit}
There is a computably compact body with properties (1) and (3)
of Theorem~\ref{high}. Both properties persist if other colored
graph components are added before compactification, provided their
palette is disjoint and their addresses satisfy
Lemma~\ref{tests}.
\end{proposition}
\begin{proof}
Apply Proposition~\ref{transfer} to $G^0$ or the indicated disjoint
union. Denote the point images of the roots by $u_*,u_x$. The orbit
of $u_*$ is exactly
\[
 \{u_*\}\ \cup\ \{u_x:x\in W\}.
\]
The map $x\mapsto u_x$ is a computable embedding and has a
continuous inverse on its compact image. Thus this orbit belongs
to $\Gamma$ by Proposition~\ref{closure} and is complete by
Lemma~\ref{universal}. Its failure to be $\sigma$-projective
follows from Proposition~\ref{beyond}. The regularity assertions
follow by restricting and extending as in Proposition~\ref{transfer}
and using Lemma~\ref{orbitcalc}. The disjoint palette prevents any
mixing of the original components with added ones. An automorphism
can fix the new vertices.
\end{proof}

\subsection{From an orbit test to isomorphism}

We next formalize a marking operation. It will also give the uniformity
in Theorem~\ref{pair}. Apply the colored subdivision and private
leaf steps of Section~\ref{compact}, with all private leaf counts
even. Retain their usual block encoding. Reserve a new singleton
block for one more leaf $l$. After choosing one of the original
vertices $o$, join $l$ just to $o$ before adding $h$. The point $h$
is added with all its star edges as before.

\begin{lemma}\label{mark}
The marked graphs corresponding to $o,o'$ are isomorphic exactly
when the original colored graph has an automorphism taking $o$
to $o'$. A projective graph on the extreme points witnessing an
isomorphism of the corresponding convex bodies gives a colored
automorphism with projective graph taking $o$ to $o'$.
\end{lemma}
\begin{proof}
First remove $h$, which remains the unique universal vertex. All
original and subdivision vertices still have at least two private
leaves, so the vertices to discard as leaves are exactly those
of degree one. Among the remaining vertices the mark is the
unique one with an odd number of leaf neighbors. Round that
count down by one and restore all the colors. The resulting
isomorphism takes $o$ to $o'$. Contract the subdivisions as
in Lemma~\ref{tests}. Conversely, a colored automorphism with
the prescribed effect extends across the subdivisions and private
leaves, with the extra leaf matched to the extra leaf. The
realization of Section~\ref{realization} and
Corollary~\ref{extras} now permit an arbitrary matching of the
isolated vertices. In the reverse direction, the actual address
maps on original vertices are Borel with fixed block positions.
Restricting a projective point graph between the bodies by
substitution of these maps gives the claimed colored map.
\end{proof}

For $G^0$, choose $o_*$ in one presentation and $o_x$ in the
other. The compact family of singletons and edges in the second
presentation changes in just one unordered pair as $x$ varies.
All other blocks and all star edges are fixed. In the interval
embedding the moving pair varies computably continuously because
$x$ occupies a single full block. Proposition~\ref{computable}
therefore gives bodies $K_*,K_x$ with exactly the stated
effectivity. Lemmas~\ref{mark} and~\ref{orbitcalc} give
\[
 \F(K_*)\cong\F(K_x) \quad\Longleftrightarrow\quad x\in W .
\]
This proves the completeness assertion of Theorem~\ref{pair}.
It remains to find a single computable winning parameter where
every witness fails projective definability.

\section{A computable game forcing nondefinable choices}\label{truth}

We strengthen the regularity failure in Theorem~\ref{pair}. We will
exclude even $\sigma$-projective graphs. This strengthens the
exclusion of any finite projective level without requiring a uniform
bound on the syntactic complexity of the tests faced on different
plays.

\subsection{Coding countable expressions}

We use binary sequences as inputs. A tuple of reals can always
be encoded by a single real using a fixed interleaving. In particular
write $\pair{z,w}$ for the alternating interleaving of two reals.
For subsets of $\C$ use the operations below.
\begin{align*}
 A&\longmapsto\C\setminus A,\\
 (A_j)_{j\in\N}&\longmapsto\bigcup_{j\in\N}A_j,\\
 A&\longmapsto\{z:\exists w\in\C\ \pair{z,w}\in A\}.
\end{align*}
A countable well-founded expression tree using these operations
and basic cylinders defines a $\sigma$-projective set. Conversely
every $\sigma$-projective subset of $\C$ has such a description. To
make this last fact and the coding conventions precise we give some
details.

Allow a leaf to test $z(i)=1$ for a specified $i$. Finite Boolean
combinations of these tests include the clopen cylinders. Finite
unions can be written as countable ones by repetitions. Countably
many trees can be placed under one new union node without creating
an infinite branch. The same holds for adding a unary operation.
By induction these expressions include the Borel sets. They are
closed under continuous substitutions among finite powers of $\C$. At a leaf substitute the clopen preimage of the bit test and, at
a projection, substitute on the input coordinates while leaving the
new witness unchanged. In fact the same proof works for Borel maps,
using a Borel expression at the leaves. Thus the conventions for
interleaving variables cause no loss. Existence of a Baire witness
can be expressed with a binary witness satisfying a Borel validity
condition. Consequently the expressions represent the full indicated
closure. All their well-founded trees have countably many nodes,
and no bound on the countable ranks is imposed.

Here is a binary coding which makes the local syntax tests clopen
at \emph{every} code. Assign to each finite sequence of natural
numbers a symbol using a fixed number of bits. Interpret the
symbols as follows.
\begin{enumerate}
\item A union has one child for each natural number.
\item Complement and projection each have the sole child numbered
zero.
\item A shift replaces the input sequence by its left shift and
uses the sole child zero.
\item A terminal test reads bit zero of the current input.
\end{enumerate}
Use any surplus symbols as copies of the terminal test. A sequence
of $i$ shifts followed by a terminal test reads bit $i$. Thus no
unbounded search for the end of a numeral is needed to interpret
a symbol. The root is the empty sequence. Only nodes reached by
following the indicated child rules are active. Every string of
bits $r\in\C$ specifies such a tree, possibly with infinite
branches. We say $r$ is valid if its active tree is well founded.
Use a computable coding of finite sequences and interleave the
finitely many bits of their symbols.

For a valid $r$, write $A_r$ for the subset of $\C$ given by
well-founded evaluation. At a shift node the substitution is
continuous. At a projection node with input $z$ the child receives
$\pair{z,w}$ for the quantified real $w$. At a union node or
complement node the input stays the same. Every
$\sigma$-projective set is some $A_r$ for a valid $r$ by the
preceding paragraph. Nothing is required of the inactive nodes.

\begin{lemma}\label{noextension}
No $\sigma$-projective set $D\subseteq\C^2$ satisfies
\[
 D_r=A_r\quad\text{for every valid }r.
\]
\end{lemma}
\begin{proof}
If it did, $\{z:(z,z)\notin D\}$ would have a valid code $b$ by
closure under complement and continuous substitution. Evaluation at
$b$ contradicts $D_b=A_b$. Values of the proposed set on invalid
codes play no role.
\end{proof}

\subsection{The declaration game}

The first player supplies $(r,z)$ in the binary part of the first
move, using interleaving. The integer component is ignored. Player
II replies with one of three declarations, using the integer
modulo three.
\[
 \text{membership},\qquad
 \text{nonmembership},\qquad
 \text{infinite branch}.
\]
The third declaration is checked as follows. At each subsequent
round II gives the next child number on a claimed branch and I's
move is ignored. An illegal choice, including trying to continue
at a terminal node, loses for II. Thus this option is winning
exactly on invalid codes.

For either of the first two declarations, carry a demanded truth
value $e\in\{0,1\}$, initially one for membership and zero for
nonmembership. Follow the active expression starting at the root,
using one subsequent round per internal node.
\begin{enumerate}
\item At complement, reverse the demand and go to the sole child.
At shift, shift the input and go to the sole child. Ignore the
moves in both cases.
\item At union, II chooses the child by the integer component
when $e=1$ and I chooses when $e=0$. Keep the demand.
\item At projection, II chooses the binary witness when $e=1$
and I chooses when $e=0$. Replace the input by the interleaving
with this witness and keep the demand.
\item At a terminal node check the bit against the demand. A mismatch
loses for II. Otherwise all further play is safe.
\end{enumerate}
Only the designated component of the chosen move is used at any
step. A play continuing forever without a mismatch or illegal
choice is safe.

\begin{lemma}\label{truthgame}
The declaration game has an effectively open losing set, admits a
winning strategy for II, and every winning strategy declares the
correct membership bit on every valid code.
\end{lemma}
\begin{proof}
A rejection uses only finitely many steps. At each step the current
node address is determined by previous integer choices and the
finitely many syntax bits already read. To test a bit after finitely
many shifts and interleavings one traces the bit back to a single
coordinate of a previously supplied real. Hence a rejection is
witnessed by finitely many integer and bit tests, uniformly
enumerable by simulating all finite partial inputs on which
rejection is detected. This gives the required open losing set.

For a valid code prove by well-founded induction at every active
node that a demand can be met by II exactly when it is correct at
the current input. At a terminal this is the test itself. The two
unary deterministic operations preserve the assertion with the
prescribed change. At union, truth requires one true child and
falsity requires every child to be false. The specified player
makes precisely the relevant choice. At projection the same
argument uses all binary sequences in place of integers. In the
universal direction assemble continuations for all possible
choices using choice. Ignored moves do not interfere because a
constant value can be fixed when extracting a continuation. Thus
there is exactly one winning declaration at a valid code. For an
invalid code II can choose any infinite branch and follow it.
Choosing these strategies for all first moves gives a strategy
for the game as a whole.
\end{proof}

It is important here that the validity test itself is never posed
as a clopen question. The only negative information requested by
the rules consists of finite checks of an attempted branch or of
a terminal truth value. Selection of the appropriate mode is left
to the strategy.

\begin{proposition}\label{nonstrategy}
There is a computable $x_0\in W$ such that no winning strategy
for II at $x_0$ has $\sigma$-projective graph.
\end{proposition}
\begin{proof}
Turn the effective enumeration of losing rectangles in
Lemma~\ref{truthgame} into a decidable code for \eqref{openset}.
Arrange that at each stage at most one rectangle is emitted, delaying
any extras. Activate the bit $(j,s)$ exactly when the rectangle
with base index $j$ is emitted at stage $s$. Testing this needs
only a bounded simulation through that stage. The extra delay in
detection of a violation does not change the winning condition.

If a winning strategy had $\sigma$-projective graph, fix the
initial integer of player I at zero and ask whether the strategy's
first response to $\pair{r,z}$ declares membership. This is a
$\sigma$-projective test by taking a Borel substitution in the graph
and existentially quantifying over the response. The set of pairs
obtained contradicts Lemma~\ref{noextension}.
\end{proof}

\subsection{Passing the obstruction through a symmetry}

The graph of a function that is given by a finite trace of calls to
a fixed function with $\sigma$-projective graph is again
$\sigma$-projective under the Borel trace conventions of
Proposition~\ref{strategy}. Indeed for each trace length the
conditions use finitely many Borel substitutions, intersections
and existential projections. Take a countable union over lengths.
Borel substitution follows either from the expression argument
above or from the Borel graph test and projection. This observation
applies also to the restriction of maps to marked address blocks.

If a successful point map from $u_*$ to $u_{x_0}$ had
$\sigma$-projective graph, restricting to the distinguished
component and the list at $x_0$ would give the tree isomorphism
of Lemma~\ref{orbitcalc} with the same property. Strategy extraction
would contradict Proposition~\ref{nonstrategy}. For isomorphisms
of the two marked bodies apply Lemma~\ref{mark} first, with the
same Borel restriction argument. This proves Theorem~\ref{pair}
and its stated strengthening. The obstruction holds even if the
proposed graph definition uses parameters that are allowed to
depend on the chosen isomorphism.

\section{Universality for equivalence relations}\label{parity}

The root comparison in Lemma~\ref{orbitcalc} gives a single
nonsingleton class on its displayed roots. We now construct a
different component with many independently varying classes. This
will prove the remaining assertion of Theorem~\ref{high}.

\subsection{A boundary operation on finite sets}

Use the set $I=\C\times\C$ of ordered pairs. For a set $Y$ let
$\mathcal P_f(Y)$ be the group of finite subsets of $Y$ under
symmetric difference $\triangle$. Define the homomorphism
\[
 \partial:\mathcal P_f(I)\longrightarrow\mathcal P_f(\C),
 \qquad
 \partial\{(z,w)\}=\{z\}\triangle\{w\}.
\]
A loop has empty boundary. An ordered pair and its reverse are
distinct elements of $I$ for distinct endpoints. The formula adds
them modulo two. For $J\subseteq I$ let $E(J)$ be the smallest
equivalence relation on $\C$ containing $J$.

\begin{lemma}\label{finitepath}
For $z,w\in\C$,
\[
 z\ E(J)\ w\quad\Longleftrightarrow\quad
 \exists h\in\mathcal P_f(J)\quad
          \partial h=\{z\}\triangle\{w\}.
\]
\end{lemma}
\begin{proof}
A finite path using pairs of $J$ in either direction yields $h$
by retaining the ordered pairs used an odd number of times.
Intermediate endpoints cancel. The length-zero path handles
$z=w$. Conversely form the finite undirected multigraph given
by $h$, retaining both orientations as separate occurrences
when present. In each component the sum of degrees is even.
If $z\ne w$ are the only vertices of odd degree they must lie
in the same component. The resulting path proves the claim.
\end{proof}

This algebra explains the use of a finite support condition. If
arbitrary infinite subsets of $I$ were permitted, the odd boundary
condition could lose its finite path interpretation. A ray running
to infinity would already create trouble for the parity argument.

\subsection{The permitted switches}

Fix a parameter $r\in\C$ and define
\[
 J_r=\{(z,w):q(r,z,w)\in W\}
\]
with $q$ as in Lemma~\ref{universal}. This prescription is used
only in the analysis of the graph. The graph construction
itself uses the bits of $q(r,z,w)$, not the test of membership in
$W$.

We describe a colored graph $D_r$ with four kinds of structural
vertices, auxiliary label leaves and attached rooted trees.
Use distinct colors for the different kinds. Include a center
of a reserved color with index leaves recording the bits of $r$.
Join the center to all structural vertices other than itself.
This keeps the component connected and allows the other kinds to
be recognized by their colors. Use the following three kinds in
addition to the center.
\begin{enumerate}
\item For every $i=(z,w)\in I$ include two vertices $b_i^0,b_i^1$
of the same color with index leaves recording the pair $(z,w)$,
without recording the superscript. Attach to $b_i^0$ by a single
edge the root of $A^{q(r,z,w)}_\varnothing$ and to $b_i^1$ the
root of $B^{q(r,z,w)}_\varnothing$. These copies have no other
links to the outside.
\item For every $f\in\mathcal P_f(I)$ include a vertex $g_f$.
For each $i\in I$ join it to just one of $b_i^0,b_i^1$, namely
$b_i^{\mathbf1_f(i)}$.
\item For each finite \emph{even-cardinality} subset $a$ of $\C$
include a vertex $t_a$. Join it to exactly those $g_f$ for which
$\partial f=a$.
\end{enumerate}
The only additional adjacencies are the ones specified at the
center and within labels and trees. All finite even subsets occur
as boundaries: pair their elements arbitrarily, taking $f$ empty
for the empty set. Thus distinct $t_a$ have distinct nonempty
sets of neighbors among the $g_f$.

We will use singleton point indices via the following convention.
Fix the computable real $z_0=0^\infty$. Represent $z\in\C$ by
\begin{equation}\label{target}
 t(z)=t_{\{z_0\}\triangle\{z\}}.
\end{equation}
The even-cardinality convention was chosen to make the neighbor
test at every $t_a$ nonvacuous. For the eventual topological
embedding it is useful to have all these vertices in a single
Cantor block, including $t(z_0)$. We give a presentation of that
form below.

\begin{proposition}\label{switch}
Every colored automorphism of $D_r$ determines a finite
$h\subseteq J_r$ such that its actions on the displayed vertices are
\begin{align}
 b_i^e&\longmapsto b_i^{e+\mathbf1_h(i)\bmod 2},\notag\\
 g_f&\longmapsto g_{f\triangle h},\qquad
 t_a\longmapsto t_{a\triangle\partial h}.\label{action}
\end{align}
Conversely each finite $h\subseteq J_r$ is realized by a colored
automorphism.
\end{proposition}

\begin{proof}
The index leaves fix the pair of vertices at each $i$ setwise.
Let $h$ be the set of indices at which the pair is exchanged.
At such an index the attached trees must be isomorphic as rooted
trees. Hence $i\in J_r$ by Lemma~\ref{match}. At first this places
no finiteness requirement on $h$.

Now consider the image of $g_\varnothing$. Its chosen bit at
every $i$ is exactly the indicator of $h$. Since it must be
a $g_f$ for some finite $f$, we conclude $h=f$ is finite.
Every other $g_f$ is then sent to $g_{f\triangle h}$ by the same
neighbor comparison. The entire fiber over any boundary $a$ is
sent bijectively onto the fiber over $a\triangle\partial h$.
This forces the action on $t_a$.

Conversely choose the matching between the two rooted trees at
each $i\in h$ and use its inverse for the opposite direction.
At the remaining indices keep the trees fixed. Permute the bit
vertices, matching their identical label leaves, and use
\eqref{action} on the last two kinds. The bit selection and
boundary equations are both preserved, as are the center and its
neighbors. These bijections give an automorphism.
\end{proof}

No semantic restriction was placed on the possible images of
$g_\varnothing$ other than the list of finite subsets used as
vertices. In particular we did not add a label to name the empty
set. Such a label would force $h=\varnothing$ and destroy the
translation action. Equally, the labels identifying $i$ on the
bit vertices carry no information distinguishing the two sides
of a permissible exchange.

\begin{corollary}\label{translationorbit}
The two vertices $t(z),t(w)$ are in the same colored orbit of
$D_r$ exactly when $z\ E(J_r)\ w$.
\end{corollary}
\begin{proof}
The desired translation has boundary
\[
 (\{z_0\}\triangle\{z\})\triangle
 (\{z_0\}\triangle\{w\})=\{z\}\triangle\{w\}.
\]
Apply Proposition~\ref{switch} and Lemma~\ref{finitepath}.
\end{proof}

\subsection{A uniform compact presentation}

The direct use of \eqref{target} poses a minor topological issue.
Encoding $a$ in lexicographically sorted order, split by its
cardinality and first disagreement positions, need not make
$z\mapsto t(z)$ continuous at $z_0$. Also, if all targets $t(z)$
were singled out by an additional color, the translation by a
general $\partial h$ need not preserve that color. We address
both points by using addresses which do not affect colors.

For every $r$ encode the targets in \eqref{target} by the full
block $(r,z)\in\C^2$. The finite set tested in adjacencies is
$\{z_0\}\triangle\{z\}$, which is determined for each individual
comparison by a finite equality test. For all remaining even
sets use sorted tuples without repetitions, requiring that they
are nonempty and are not pairs containing $z_0$. Both address
formats receive the same structural color. Every even set thus
has exactly one address. Within the first block no equality test
is needed to decide validity or color. Use the unsplit block
for these vertices, and perform the equality tests involving
$z_0$ only in the blocks for subdivisions of edges. The
construction in Lemma~\ref{tests} permits leaving this original
block intact because its source-coordinate maps from edge
blocks remain projections or duplications.

Similarly encode $f$ by a lexicographically sorted finite list
of ordered real pairs. The validity of the list, membership of
a specified $i$ in it and the equality of its odd boundary with
a specified $a$ all need only finitely many comparisons of the
displayed reals. To test the boundary, partition the finitely
many endpoints by equality, count the occurrences in each class
modulo two and compare to the claimed list. The center's label
leaves and the bit vertices' labels use finite bit tests.
All comparisons across components include equality of the real
$r$ at the two endpoints. The game trees are addressed as in
Section~\ref{orbit}, using that each demanded bit of $q(r,z,w)$
has a finite input test. Thus the disjoint union
\[
 G^1=\coprod_{r\in\C}D_r
\]
satisfies Lemma~\ref{tests}. Its palette can be kept disjoint
from the one used for $G^0$ by adding a fixed tag to all colors.

\begin{remark}
When one uses fixed-equality addresses it is harmless to keep a
constant such as $z_0$ as an extra coordinate subject to the
condition of being that constant, provided it is actually
implemented by substitution. In the preceding construction
a comparison of a coordinate with $z_0$ is treated in the equality
case by substituting the all-zero sequence, and in the unequal case
by recording the first one. The endpoint maps on edge blocks can
therefore include constant coordinates, whose prefix conditions
are decidable. No singleton in a Cantor coordinate is being
assumed clopen.
\end{remark}

\subsection{Proof of universality}

Apply Proposition~\ref{transfer} once to $G^0\sqcup G^1$. This
gives the promised single body $K$. The first and third assertions
of Theorem~\ref{high} hold by Proposition~\ref{oneorbit}. Let
$L$ be the image in the body of the full target block $(r,z)$
just described, and write $v(r,z)$ for its points. It is a
computably embedded Cantor space by the binary interleaving
and moment-curve construction. Since the center labels force $r$
to be preserved, Corollary~\ref{translationorbit} gives
\begin{equation}\label{eqrelation}
 v(r,z)\sim_K v(r',w)\quad\Longleftrightarrow\quad
 r=r'\ \land\ z\ E(J_r)\ w .
\end{equation}
The relation on the right belongs to $\Gamma$. Indeed test for
a finite path, allowing its length zero and either orientation
at each step. For fixed positive length the intermediate points
are existentially quantified reals and each step is a continuous
preimage of $W$ or a union of two such tests. Take the countable
union over lengths and use Proposition~\ref{closure}. The equality
test on $r$ is closed. This gives the upper bound on $L^2$.

For any equivalence relation $R\in\Gamma(\C^2)$ select $r$ with
$J_r=R$ by Lemma~\ref{universal}. Then $E(J_r)=R$, and
$z\mapsto v(r,z)$ is a continuous injection pulling $\sim_K$
back to $R$. This proves Theorem~\ref{high} in full.

\begin{corollary}\label{allprojective}
Every $\sigma$-projective equivalence relation on Cantor space
continuously embeds into the orbit relation of this single face
order. Every analytic equivalence relation on a standard Borel
space Borel reduces to it.
\end{corollary}
\begin{proof}
The first assertion follows from the closure argument in
Proposition~\ref{beyond}. For the second realize the standard
Borel space as a Borel subset of $\C$. Regard the analytic relation
as a subset of $\C^2$ and add the diagonal off the domain.
This gives an analytic equivalence relation on all of $\C$, so
the first assertion applies. Restrict the resulting embedding
to the given realization.
\end{proof}

The target block is used as a domain for testing an equivalence
relation. It need not be a union of whole orbits. An automorphism
witnessing an equivalence of two targets may carry other elements
of the block to non-target even sets. The proof of \eqref{eqrelation}
uses the action of the full group, with no setwise-stabilizer
restriction.

\section{The Borel orbit test on the same body}\label{borelgame}

The absence of a projective witness in Theorem~\ref{pair} concerns
one computable parameter. We can also measure the complexity of
asking for a Borel witness as the parameter varies. The following
classification takes place entirely within the objects already
constructed.

Write $W_{\rm Bor}$ for the codes of games in \eqref{openset}
where II has a Borel winning strategy. Allow Borel functions with
arbitrary real parameters. For the points from
Theorem~\ref{high} define
\[
 B_*=\{x:\exists f\in G_{\rm Bor}\quad f(u_*)=u_x\},
\]
where $G_{\rm Bor}$ is the group of face-order automorphisms Borel on atoms in both directions, writing $f(u)$ for the point corresponding to $f(\{u\})$.

\begin{theorem}\label{Borelcomplete}
$B_*=W_{\rm Bor}$ is $\sig^1_2$-complete under continuous preimages
from Cantor space. Hardness holds via maps whose entire image
lies in $W$. Thus even under the promise that an abstract
automorphism exists, deciding existence of a Borel one has the
stated lower bound.
\end{theorem}

The equality is already proved. We give the two complexity bounds
separately, since a direct attempt to quantify over Borel graphs
of functions can give an unnecessary real quantifier for totality.

\subsection{Coding a strategy by its bits}

\begin{lemma}\label{strategyupper}
$W_{\rm Bor}$ belongs to $\sig^1_2$.
\end{lemma}
\begin{proof}
A Borel subset of a countable disjoint union of finite products
of $\M$ can be coded by a countable well-founded expression tree
using complement, countable union and basic clopen sets. For
instance use the symbols of Section~\ref{truth} without projection,
with the input coded as a binary real by a Borel injection with
Borel image. Every Borel predicate on the domain extends from
the image to a Borel set of binary reals. The well-foundedness
test is coanalytic, since a branch is a real witness to failure.

For a valid code and a given input, the truth values of all its
active nodes have a unique assignment satisfying the local
evaluation rules. Existence follows by well-founded recursion,
and uniqueness follows by induction from the leaves. Verification
of a proposed assignment is Borel: a union node tests countably
many child values and the other instructions are deterministic.
Consequently both truth and falsity at a valid code have existential
real certificates, with Borel checking. The certificates can be
bundled for countably many valid codes and inputs.

Guess a sequence of codes for the predicates on history-move pairs
which say that the integer response is $j$ for each $j\in\N$,
and for the predicates which say that bit $i$ of the binary response
is one for each $i\in\N$. Demand that all codes be well founded.
For each history-move pair exactly one integer predicate must hold.
A failure at any pair has a real witness, by giving the pair and
truth assignments to all integer predicates. There is no analogous
restriction on the binary bits. Thus the codes provide a total
Borel strategy under coanalytic conditions.

Finally a loss consistent with these codes is witnessed by a finite
sequence of moves, a detection at its end, and evaluations verifying
the prescribed replies. A detected finite loss can be extended to
a full play by totality of the strategy. Thus excluding all such
witnesses is coanalytic and is equivalent to winning. Projecting
over the single real listing the Borel codes proves the bound.
\end{proof}

\subsection{A choice followed by a challenge}

Fix any $\sig^1_2$ set $A\subseteq\C$. By the projective normal
form write
\begin{equation}\label{witnessnormal}
 z\in A\quad\Longleftrightarrow\quad
 \exists w\in\C\ \nexists y\in\B\quad (z,w,y)\in D ,
\end{equation}
where $D\subseteq\C^2\times\B$ is closed. Here the notation
$\nexists y$ applies to the full membership test on the right.
Indeed a coanalytic predicate on $(z,w)$ has analytic complement,
a projection of a closed set with a Baire witness. In passing to a
Cantor existential variable, a Baire real can be coded in a Borel
subset of $\C$ and the validity test included in the coanalytic
predicate.

Use the binary run encoding of $y\in\B$ by a real $u$ with infinitely
many zeros. Let $D'$ be the set of $(z,w,u)$ such that $u$ is
valid and the decoded triple belongs to $D$. This is $G_\delta$.
The validity condition is $G_\delta$ and the decoder is continuous
on its domain, so the membership test is relatively closed there.
Consequently choose closed subsets $F_j\subseteq\C^3$ with
\[
 \C^3\setminus D'=\bigcup_{j\in\N}F_j.
\]
The representation by closed sets is useful because the next
move may name a closed certificate of invalidity. An open
alternative left directly in a winning condition might destroy
closedness of the game.

The game at parameter $z$ has three steps.
\begin{enumerate}
\item Ignore I's first move. II chooses the real $w$.
\item I chooses the real $u$. II either names a natural number $j$
or chooses the continuation option. Encode these alternatives by
the integer component of the reply.
\item If $j$ was named, II wins exactly when $(z,w,u)\in F_j$.
For the continuation play the fixed game at $x_0$ from
Proposition~\ref{nonstrategy}, starting afresh with the next
first-player move.
\end{enumerate}
All unspecified components are ignored. The joint winning set
is closed: in each clopen choice of the integer reply we require
a closed condition, and these choices exhaust the play space.
By the continuous coding in Lemma~\ref{universal} this gives a
continuous map $z\mapsto x(z)$ to the codes of \eqref{openset}.
The coding preserves the moves themselves and the set of winning
strategies, including their Borel regularity.

For every $z$ an arbitrary winning strategy exists, by taking the
continuation option and playing a winning strategy at $x_0$. If
\eqref{witnessnormal} holds, choose a fixed witnessing $w$. For
each $u$ choose the least $j$ with $(z,w,u)\in F_j$. This is
Borel as a function of $u$ because each test is closed. The
parameter $w$ is allowed. Fill all unused histories by constant
values, respecting the prescribed output on the two active rounds.
This gives a Borel winning strategy.

Conversely fix a Borel winning strategy and fix I's first move.
Let $w$ be the reply's real part. If some $u$ has
$(z,w,u)\in D'$, use that $u$ as the next real of I with any
specified integer component. No $j$ is then successful, so the
continuation is forced. Restriction to this fixed initial history
would give a Borel winning strategy at $x_0$. This contradicts
Proposition~\ref{nonstrategy}. We conclude that the original $w$
witnesses \eqref{witnessnormal}. This proves Theorem~\ref{Borelcomplete}.

\begin{corollary}\label{Borelpairs}
For the family of Theorem~\ref{pair} the set of parameters admitting
an isomorphism with Borel action on points in both directions is
also $\sig^1_2$-complete, with the same promise for hardness.
\end{corollary}
\begin{proof}
Extraction from a marked comparison gives a Borel winning strategy
by restriction and Proposition~\ref{strategy}. For the converse,
the strategy gives an isomorphism on the marked graph with Borel
inverse, including the private leaf extensions. It remains to
match the two sets of extra isolated extreme points. These are
Borel sets since the extreme sets are $G_\delta$ and the marked
vertex sets are compact. Both are uncountable by
Corollary~\ref{extras}. The Borel isomorphism theorem for
uncountable standard Borel spaces \cite[Theorem 15.6]{Kechris}
supplies the required matching. Extend the graph isomorphism to
the face order.
\end{proof}

Thus two distinct parameter sets occur in one family. The abstract
test is complete for closed games on reals and exceeds the
$\sigma$-projective sets. The Borel test is at the second existential
projective level, even when all parameters under consideration pass
the abstract test. Neither conclusion identifies a low-complexity
choice of abstract isomorphisms.

\section{Localization in the Hausdorff metric}\label{local}

The examples of Theorem~\ref{high} arise by realizing graphs on
a moment curve in a ball. We finish by showing that the orbit
phenomena occur arbitrarily near any prescribed four-dimensional
body. We include effective details since prescribing a small
Hausdorff perturbation and prescribing all of the nonsingleton
proper faces impose quite different constraints.

\begin{theorem}\label{density}
Let $K_0\subset\R^4$ be any convex body and let $\eps>0$. There
is a computably compact body within Hausdorff distance $\eps$ of
$K_0$ satisfying Theorems~\ref{high} and~\ref{Borelcomplete}.
There is also a family as in Theorem~\ref{pair}, including its
fixed comparison body, entirely within that neighborhood. Given
a compact name of $K_0$ and a positive rational tolerance, the
construction is uniform.
\end{theorem}

\subsection{A strictly convex container}

We first construct a strictly convex compact body $D$ close to
$K_0$ with an available interior ball. One can use the following
elementary approximation argument. For every $y\notin K_0$ there
is a closed ball containing $K_0$ strictly and missing $y$.
Indeed choose a unit vector $u$ and number $a$ with
\[
 \max_{x\in K_0}u\cdot x<a<u\cdot y.
\]
A ball centered at $-Ru$ and of radius $R+a$ has the membership
test
\[
 2R(u\cdot x-a)\le a^2-\|x\|^2.
\]
For sufficiently large $R$ there is strict inclusion of $K_0$
and strict exclusion of $y$. A small perturbation permits a
rational center and radius.

Begin with a large rational ball strictly containing $K_0$.
In this ball the points at distance at least $\eps/3$ from $K_0$
form a compact set. Finitely many of the above open exteriors cover
it. Intersect the corresponding closed balls with the original
large ball. The result $D$ satisfies
\begin{equation}\label{container}
 K_0\subset\operatorname{int}D,\qquad
 \max_{y\in D}\dist(y,K_0)<\eps/3 .
\end{equation}
It is strictly convex since every proper interior point of a
nontrivial segment between two of its points lies strictly inside
each of finitely many balls.

For uniformity, enumerate candidate finite intersections with a
certified interior rational ball. A compact name of each candidate
is available by enumerating strict rational points and the open
complement and using the covering argument of
Proposition~\ref{computable}. Strict containment of $K_0$ can be
tested from the maxima of distances to the centers. The second
condition in \eqref{container} is also semidecidable, since distance
to a computably compact set is computable and its maximum over a
computably compact domain is computable by finite approximations.
Dovetail the strict tests, so a candidate at an equality can never
block the search.

Let $c$ be a rational point of the interior ball of $D$. For a
small positive rational $\theta<1$ set
\[
 D^-=(1-\theta)D+\theta c .
\]
Then $D^-\subset\operatorname{int}D$ and
$\hd(D^-,D)\le\theta\diam D$. Choose $\theta$ so the latter bound
is less than $\eps/3$. Let $a=\min_{x\in D}x_4$. Then
\[
 \min_{x\in D^-}x_4=a+\theta(c_4-a)>a .
\]
Choose a rational $w\in\operatorname{int}D$ with
$w_4<\min_{x\in D^-}x_4$. Such choices exist by mixing a minimizer
with $c$, then approximating. Both strict tests are effective.

\subsection{Inserting the prescribed segments}

Use the compact vertex sets of Section~\ref{compact} in $[0,1/4]$.
Replace their images on the moment curve by
\[
 \widetilde v(t)=w+v(\delta t),
 \qquad v(s)=(s,s^2,s^3,s^4),
\]
with $\delta>0$ rational sufficiently small. For all
$t\in[0,1/4]$ these points are strictly inside $D$, by the
positive margin at $w$. The marked graph and the compact family
of its pairs and singletons are unchanged in parameter space.

For a two-tuple $\alpha=(\alpha_1,\alpha_2)$ with both entries in
$[0,1/4]$, form the affine functional $p^\delta_\alpha$ by
\[
 p^\delta_\alpha(w+v(s))
     =-(s-\delta\alpha_1)^2(s-\delta\alpha_2)^2 .
\]
As $\delta\to0$, these functionals converge uniformly on $D$,
uniformly in $\alpha$, to $-(x_4-w_4)$. Indeed their coefficients
are polynomials in the two scaled parameters in the translated
coordinates. By construction the limiting functional is strictly
negative on $D^-$. Fix a small rational $\delta\le1$ and a rational
$\rho>0$ such that
\[
 \max_{\alpha\in[0,1/4]^2,\ x\in D^-}p^\delta_\alpha(x)
     <-2\rho .
\]
The maximum is over a computably compact set. The same bound holds
at a point of $\partial D$ where the fourth coordinate is maximal
after possibly reducing $\delta$ and $\rho$. For example, enforce
it uniformly on the part of the bounding box of $D$ satisfying
$x_4\ge h$, with $h$ any rational strictly between $w_4$ and
$\min_{D^-}x_4$. This also supplies the first bound.

Choose a rational ball of radius $R$ about zero containing $D$
in its interior and use \eqref{penalty} there. For each tuple
let $A_\alpha$ be the convex hull of its two marked images.
Choose rational $\lambda>0$ with
\[
 \lambda(2R)^4<\rho,\qquad
 \lambda L^4<1/2,
\]
where $L$ bounds the Lipschitz constant of the unscaled $v$ on
$[0,1]$. Inside $D$ impose the inequalities
\[
 p^\delta_\alpha(x)+\lambda\Phi_{A_\alpha,4}(x)\le0
\]
for all tuples belonging to the given family. The right choice
of powers can be checked directly at a marked point $t$. If
$m=\min_i|t-\alpha_i|$ then
\[
 -p^\delta_\alpha(\widetilde v(t))\ge\delta^4m^4,\qquad
 \lambda\Phi_{A_\alpha,4}(\widetilde v(t))
 \le\lambda L^4\delta^4m^4 .
\]
Thus all marked points remain and the penalty is strict away
from the two entries. The entire set $D^-$ is strictly feasible
for the added constraints. Denote the intersection by $K'$.

Proposition~\ref{active} works with the strictly convex container
$D$ in place of the ball: the penalty is defined on the larger
ball, and the only use of the container at a boundary point is
that every support of the container meets it in a singleton.
Hence the nonsingleton proper faces are exactly the prescribed
segments. Around a point of maximal fourth coordinate an open
boundary patch of $D$ survives, by the uniform strict inequalities.
It gives continuum many isolated point vertices, just as for the
unit ball. The compact name procedure applies using the ball tests
for $D$ and the uniform margin on $D^-$. The choices made so far
depend on $K_0,\eps$, and are independent of which of the marked
graphs we insert.

Finally $D^-\subseteq K'\subseteq D$, so
$\hd(K',K_0)<2\eps/3$ by \eqref{container}. The address encoding
on the marked curve has continuous computable inverse given by
the translated and rescaled first coordinate. All order and
regularity transfers therefore remain valid, and the marked
family varies computably continuously in its parameter. Even
for an arbitrary $K_0$ the final recipe uses only finitely many
rational choices from this approximation argument and the fixed
computable graphs of the earlier sections. It thus produces
computably compact examples in every prescribed neighborhood.
This proves Theorem~\ref{density}.

\begin{corollary}\label{phenomena}
Every Hausdorff neighborhood of a four-dimensional body contains
two computably compact bodies with isomorphic face orders and
without any isomorphism having $\sigma$-projective graph on
point faces. In the same neighborhood there is a computably
compact body on which the point action is transitive.
\end{corollary}
\begin{proof}
Use the fixed comparison and the parameter $x_0$ in the localized
family. For the transitive example take just the strictly convex
container $D$. Every nonempty proper face of $D$ is a point.
\end{proof}

\section{Recovering the incidence data in Hausdorff distance}\label{inverse}

Our completeness assertions were stated on parameters to keep
separate the coding of a body and its abstract classification.
There is also a metric feature of the geometric construction.
The parameters need not be presented along with a body on the
compact families used above. We first prove an inverse estimate
for the general simplex construction.

\begin{theorem}\label{holder}
Let $\Simp,\Simp'$ be nonempty closed hereditary families of
nonempty sets of size at most $k$ in $[0,1/4]$, with their
respective singleton sets allowed to vary. For the uniform bodies
in \eqref{body} there are constants $c_k,C_k>0$ depending only
on $k$, with computable choices, such that
\[
 c_k\,\hd(\Simp,\Simp')^{2k}
   \ \le\ \hd(K(\Simp),K(\Simp'))\
   \le\ C_k\,\hd(\Simp,\Simp') .
\]
Consequently the map from these compact families to bodies is a
topological embedding with a uniform H\"older inverse on its image.
\end{theorem}

\begin{proof}
The upper bound is Proposition~\ref{lipschitz}. Write $d=2k$ and
$h=\hd(\Simp,\Simp')>0$. Interchange the two families if necessary
and choose $S\in\Simp$ with $\dist(S,\Simp')=h$. This choice is
possible by compactness. For each $B\in\Simp'$ at least one $s\in S$
has $\dist(s,B)\ge h$. Indeed, if each $s$ has a match in $B$ at
distance strictly less than $h$, retain only these finitely many
matches. The retained subset is nonempty and belongs to $\Simp'$
by heredity. It is at Hausdorff distance strictly less than $h$
from $S$, a contradiction.

Put $z=|S|^{-1}\sum_{s\in S} v(s)$. For any tuple $a$ with
support in $\Simp'$, the constraint function $g_a$ of
\eqref{body} is nonpositive on every $v(s)$. By the preceding
paragraph it has value at most $-h^d/2$ on at least one of them.
This point may depend on $a$. Averaging over $S$ handles all
constraints at once, giving
\begin{equation}\label{averageslack}
 g_a(z)\le -\frac{h^d}{2|S|}\le -\frac{h^d}{2k}.
\end{equation}

All $g_a$ have a common computable Lipschitz bound $L_d'$ in the
unit ball. For example the affine gradients have norm at most
$2^d$ by the coefficient bound. The function
$r^d u^{1-d}$ on $0\le r\le2$, $1\le u\le2$ has partial derivative
bounds $d2^{d-1}$ and $(d-1)2^d$. Use the distance Lipschitz
bound one and the bound two for $\tau$ to take
\[
 L_d'=2^d+\lambda\bigl(d2^{d-1}+2(d-1)2^d\bigr).
\]
Also $\|z\|\le1/\sqrt{15}$ by the curve estimate. Hence the closed
ball of radius
\[
 r=h^d\min\{1/2,(2kL_d')^{-1}\}
\]
about $z$ lies in $K(\Simp')$, by \eqref{averageslack}.

On the other hand $z$ lies in the simplex for $S$ in $K(\Simp)$.
Take its exposing affine functional from any tuple with support
$S$. The unit direction $u$ of its nonzero linear part points
outward. Since $K(\Simp)$ is contained in the supporting half-space,
$z+ru$ has distance at least $r$ from $K(\Simp)$. It belongs
to $K(\Simp')$. This proves the bound.
\end{proof}

An important part of this argument is that uniform slack at the
barycenter does not require a common missing vertex for all
constraints. For example, every proper nonempty subset of a given
set may occur in the second family while the set itself is
missing. Each constraint may then have a different vertex witnessing
the strict inequality. The finite cardinality bound controls the
loss in taking the average.

\begin{corollary}\label{compactfamily}
There is a compact Cantor set of bodies in $\R^4$ on which
abstract face-order isomorphism is a member of $\Gamma$ universal
for equivalence relations in $\Gamma$, with the subspace Hausdorff
topology. On another compact Cantor set of bodies the comparison
against a fixed body is $\Gamma$-complete. These families admit
computable parametrizations with computable inverses on their ranges.
\end{corollary}
\begin{proof}
Use the uniform unit ball construction for the families of
Corollary~\ref{families} and Theorem~\ref{pair}. In each family
different parameters give different added pairs. Indeed the new
leaf occupies one fixed block and, apart from the edge to $h$,
has just its single marked neighbor, which varies injectively.
Thus the compact families of pairs and singletons differ. By
Theorem~\ref{holder} the corresponding bodies differ as well.

The continuous injections on the compact Cantor domains are
homeomorphisms onto their images. The game membership assertions
pass by continuous substitution in either direction. To recover
a parameter effectively, for each desired prefix length consider
the finitely many cylinders of that length. The image of each is
computably compact in the Hausdorff space by uniform computable
continuity on the cylinder. More explicitly, a computation of an
output net to a prescribed tolerance reads a finite portion of
the input. Enumerate such halting prefix computations and use
compactness to find a finite cover of the cylinder by them.
Their output nets, viewed as points of the hyperspace, approximate
the compact image. Distance from the input body to each image is
therefore computable. All but one of these distances are positive,
so by eliminating those certified positive one obtains the
requested prefix.
\end{proof}

\subsection{Finite approximations which retain incidence}

There is a useful distinction between approximation of the convex
body alone and approximation together with the designated incidence
pattern. We describe a finite approximation of the latter kind.
For any compact $\Simp$ choose a finite $\eta$-net from $\Simp$.
Include all nonempty subsets of the selected members. This is still
a subfamily of $\Simp$ and is $\eta$-dense. Its vertex set is finite.
Choose distinct rational perturbations of these vertices by less
than $\eta$ in $[0,1/4]$, retaining every listed subset under the
relabelling. The resulting hereditary family is within $2\eta$
in Hausdorff distance. Its body from \eqref{body} is within
$2C_k\eta$ of the original body, and has exactly the specified
proper faces and extra isolated singletons.

These approximants admit rational second-order cone lifts of order
linear in the number of listed faces for fixed $k$. To see this,
use all the ordered $k$-tuples of each support, at most $k^k$ per
support. For a tuple introduce $y$ as a convex combination of its
marked points and variables $r,u,t$ with
\[
 r\ge\|x-y\|,\qquad
 u=-p_a(x)/\lambda\ge0,\qquad
 1\le t\le 2-\|x\|^2 .
\]
Require
\[
 r^d\le u\,t^{d-1}.
\]
Projection onto $x$ gives exactly the constraint of \eqref{body}:
use a nearest $y$ and the largest permissible $t$ in one direction,
and monotonicity in the other. For a power of two $N$ with
$d\le N<2d$ use a binary tree of geometric means. Its leaves are
one $u$, $d-1$ copies of $t$ and $N-d$ copies of $r$.
At each internal vertex impose nonnegativity and the inequality
that its square is at most the product of the two children. Require
the root to be at least $r$. By taking the largest possible internal
values this is equivalent to $r^N\le u t^{d-1}r^{N-d}$, with the
usual empty product convention. Cancellation works for $r>0$ and
the requirement is automatic for $r=0$. The quadratic condition
$z^2\le ab$ on nonnegative variables is
\[
 \|(2z,a-b)\|\le a+b .
\]
The vector version with $b=1$ handles the bound on $\|x\|^2$.
This proves the lift assertion with rational coefficients.

This last approximation uses the original simplex distance, whereas
the finite spectrahedra of Section~\ref{stability} use affine
distances and a separate parameter choice. Here the metric
approximation and the facial prescription hold simultaneously.
Every finite approximant has a finite nonisolated edge graph.
The limit can have the complete orbit of Theorem~\ref{high}.

\section{Further consequences and questions}\label{last}

\subsection{Finitely many marked points}

The constructions can encode more than an unmarked comparison.
In the low-dimensional direction, for any prescribed finite number
of distinguished extreme points the same $\del^1_2$ upper bound
holds with the requirement that an isomorphism take the listed
points to their respective counterparts. Indeed, in the countable
description of Proposition~\ref{isoupper} add unary labels to the
branch indices and finite marks on the path components. The proof
of Lemma~\ref{types} allows these marks. The uniform test for a
vertex to be in an unmarked component uses the failure of a
finite collection of Borel connectivity tests to the named
nonbranch points. Type multiplicities still satisfy
Lemma~\ref{card}, with the same proof. This establishes the
upper bound, allowing repetitions in the distinguished tuple.

In dimension four even a single named point in one fixed body
already gives the complete comparison of Theorem~\ref{high}.
Moreover, the construction on the Cantor block $L$ gives a
stronger assertion when the two bodies in a comparison may vary.

\begin{corollary}\label{families}
There is one computably continuous family of four-dimensional
convex bodies, indexed by a Cantor space, on which the face-order
isomorphism relation belongs to $\Gamma$ and is universal for
equivalence relations in $\Gamma$.
\end{corollary}
\begin{proof}
Use the presentation of $G^0\sqcup G^1$ in the proof of
Theorem~\ref{high}. Choose the extra leaf of Lemma~\ref{mark}
at the target vertex $v(r,z)$ in the presentation before
constructing the body. All target addresses occur in one full
block. The only moving pair of parameters therefore varies
computably continuously. The abstract isomorphism criterion is
exactly \eqref{eqrelation} by the marking lemma. Apply the
membership and universality proofs following that equation.
\end{proof}

In particular there is a continuous reduction of isomorphism
of countable graphs on $\N$ to isomorphism on this fixed family.
Indeed a countable graph is coded by its binary edge table, and
a bijection of $\N$ witnessing isomorphism can be specified by
a real together with Borel tests of totality, injectivity,
surjectivity and adjacency. The relation is analytic. Its full
domain is a Cantor space under the edge-table convention, so
no merely measurable identification of the domain is needed.

\subsection{What the orbit theorem leaves open}

There is a gap between the $\del^1_2$ bound in dimension three
and the countable orbit classification for each fixed body there.
Our proof uses analytic witnesses to count components of each
type. It would be useful to determine the exact complexity of
isomorphism on all three-dimensional bodies, in particular whether
some of the analytic counting tests can be avoided by exploiting
convexity.

In dimension four the game upper bound was proved on specified
sets of points and specified parameters. A classification for
all graph-like face orders would need to address graphs with
compact incidence beyond the trees and finite parity constraints
used here. It is natural to ask whether game quantification alone
is sufficient on the entire class of bodies whose nonempty
proper faces are exposed points or segments.

A third question concerns restrictions on the boundary. Our
lower bounds permit a continuum of unrelated point faces outside
the prescribed graph and use supporting inequalities indexed by
a compact set. Can one impose further regularity on the boundary
and still obtain the orbit and isomorphism lower bounds? The
finite spectrahedral construction isolates one geometric part of
this question. An infinite presentation with the same incidence
properties and substantially stronger regularity would require
additional control at limits of adjacent pairs.

\end{document}